\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,textwidth=6.2in,textheight=8.9in,
  hcentering,top=1.05in,footskip=27pt]{geometry}
\usepackage{amsmath,amsthm,booktabs,array,tabularx}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb}
\usepackage[hidelinks]{hyperref}

\hypersetup{
  pdftitle={Stateless Unbounded Adaptive Full Attribute-Hiding Hidden Vector Encryption from Polynomial-Modulus Plain LWE and a Switching Obstruction for Inner-Product Encryption},
  pdfauthor={Qian Peng and Peiwei Wu},
  pdfsubject={Hidden vector encryption, predicate encryption, full attribute hiding, adaptive security, plain decision-LWE, polynomial modulus, inner-product encryption, switching lower bounds}
}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}

\newcommand{\Adv}{\operatorname{Adv}}
\newcommand{\TV}{\operatorname{TV}}
\newcommand{\up}{\operatorname{up}}
\newcommand{\dig}{\operatorname{dig}}
\newcommand{\diag}{\operatorname{diag}}

\newcommand{\spanop}{\operatorname{span}}
\newcommand{\nextpos}{\operatorname{next}}
\newcommand{\NCone}{\mathrm{NC}^1}
\newcommand{\Ftwo}{\mathbb{F}_2}
\newcommand{\Fthree}{\mathbb{F}_3}
\newcommand{\Fp}{\mathbb{F}_p}
\newcommand{\Zring}{\mathbb{Z}}
\newcommand{\calD}{\mathcal{D}}
\newcommand{\calG}{\mathcal{G}}
\newcommand{\calX}{\mathcal{X}}
\newcommand{\calH}{\mathcal{H}}
\newcommand{\calC}{\mathcal{C}}
\newcommand{\calL}{\mathcal{L}}
\newcommand{\calR}{\mathcal{R}}
\newcommand{\rmtar}{\mathrm{tar}}
\newcommand{\rmsh}{\mathrm{sh}}
\newcommand{\rmrec}{\mathrm{rec}}
\newcommand{\rmout}{\mathrm{out}}
\newcommand{\rmdec}{\mathrm{dec}}
\newcommand{\rmsrc}{\mathrm{src}}
\newcommand{\rmin}{\mathrm{in}}

\title{\vspace{-1.8em}\large\bfseries
Stateless Unbounded Adaptive \texorpdfstring{F\kern.05em u}{Fu}ll Attribute-Hiding\\[3pt]
Hidden Vector Encryption from Polynomial-Modulus Plain LWE\\[3pt]
and a Switching Obstruction for Inner-Product Encryption}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{\texttt{qianpeng@student.unimelb.edu.au}}\kern.48pt.} \and Peiwei Wu}
\date{2027-01-03}

\AtBeginDocument{\renewcommand{\setminus}{\smallsetminus}}
\newcommand{\doilink}[1]{\href{https://doi.org/#1}{\texttt{\detokenize{#1}}}}
\newcommand{\eprint}[1]{\href{https://eprint.iacr.org/#1}{\texttt{#1}}}

\begin{document}
\maketitle

\begin{abstract}
From plain decision-LWE with polynomial modulus and modulus-to-noise ratio, we construct stateless public-key hidden vector encryption (HVE) with adaptive two-sided full attribute hiding in the standard model. A classical PPT distinguisher may pool any polynomial number of keys. When the payloads agree, it may repeatedly request independently randomized keys for any pattern accepting both challenge words.
The pattern has a wildcard wherever the words differ, so its keys omit every source the proof switches. Setup, algorithms, object sizes and the assumption are independent of the query count.

For zero-test inner-product encryption (IPE), we bound the cost of this aligned full-column-rank switching method. The rectangle cover theorem of Angluin, Antonopoulos, Fisman and George gives the exact binary static cost $2^d-1$.
For fixed prime $p$ and $N=p^d$, we sample a uniform nonzero $x$, make $u\ge1$ independent uniform draws with replacement from $x^\perp$, and sample $y^*$ independently and uniformly outside $x^\perp$. We compute each rule's exact probability of covering $y^*$ while avoiding the list. The maximum has sharp order $\Theta_p(1/u+1/N)$, forcing randomized weight $\Omega_p((1-\epsilon-\gamma)\min\{u,N\})$ for positive residual $1-\epsilon-\gamma$. On binary inputs, basis and low-weight tests give the lower bound $(1-\epsilon-\gamma)(2^d-1)$ for linear and bounded-degree polynomial inactivity, respectively. Unrestricted IPE with these security guarantees remains open.
\end{abstract}

\begingroup
\footnotesize
\setlength{\parskip}{0pt}
\makeatletter
\renewcommand{\l@section}[2]{%
  \addpenalty\@secpenalty
  \addvspace{1.2pt plus 0.5pt}%
  \@tempdima 1.8em
  \begingroup
    \parindent \z@ \rightskip \@pnumwidth
    \parfillskip -\@pnumwidth
    \leavevmode \bfseries
    \advance\leftskip\@tempdima
    \hskip -\leftskip
    #1\nobreak\hfil \nobreak\hb@xt@\@pnumwidth{\hss #2}\par
  \endgroup}
\makeatother
\setcounter{tocdepth}{1}
\renewcommand{\contentsname}{\normalsize Contents}
\vspace{-0.4em}
\tableofcontents
\endgroup
\clearpage

\section{Introduction, Statement of Results, and Related Work}\label{sec:intro}

A key for $(1,*,0)$ decrypts messages addressed to $100$ and $110$ alike. Suppose the two messages agree. Full attribute hiding requires the encryptions to remain computationally indistinguishable even to a client who requests this key repeatedly. Yet successful decryption puts a nonzero reconstruction vector in the kernel of the sharing matrix. The simulation we use for a rejecting key requires full column rank on those same columns.

In hidden vector encryption (HVE), the wildcard identifies a coordinate the proof can change without disturbing this key. Part~I (Sections~\ref{sec:params}\kern.32pt--\kern.32pt\ref{sec:gaussian}) builds adaptive public-key HVE from plain decision-LWE with polynomial parameters by assigning a separate source of randomness to each coordinate. In zero-test inner-product encryption (IPE), the challenge pair $(0,x)$ with equal payloads admits every label in $x^\perp$. Part~II (Sections~\ref{sec:obs-spec}\kern.32pt--\kern.32pt\ref{sec:boundary}) asks how many switches a reduction must prepare in advance to accommodate all these labels. For the aligned switching method defined below, we determine the binary static cost and the sharp order of the randomized capacity at each fixed prime.

\subsection{Security model and main HVE theorem}\label{sec:hve-statement}

Let $d \ge 1$ and $t \ge 1$ be the binary word and payload lengths, with efficiently computable public polynomial bounds. A label $y \in \{0,1,*\}^d$ accepts $x \in \{0,1\}^d$ if $y_j = x_j$ at every position $j \in \{1,\ldots,d\}$ with $y_j \ne *$. On input $(x, m_{\rmin})$ the output is the payload $m_{\rmin} \in \{0,1\}^t$ on acceptance and $\bot$ on rejection. For a finite alphabet, an injective fixed-length code for each symbol and a full block of wildcards for each wildcard preserve this test. Symbol equality is bitwise equality, so the encoding needs no enumeration of words and allows arbitrary polynomial bit lengths.

A client receives the public key and adaptively requests keys for labels $y$. It then submits two equal-format inputs $(x^0, m^0), (x^1, m^1)$ and receives a fresh public encryption of $(x^b, m^b)$ for a hidden bit $b \in \{0,1\}$. Adaptive key requests may continue after the challenge. The issuer keeps no state between calls and uses independent fresh coins even for a repeated label.

Each requested label must give the same output on $(x^0, m^0)$ and $(x^1, m^1)$. Thus a \emph{common-accepting} key, one that accepts both $x^0$ and $x^1$, is legal precisely when $m^0 = m^1$. We check earlier requests at challenge time and later ones before issuing the key.

On a valid completed run the score is the client's output bit $b'$. An illegal history, a malformed request, a missing challenge or failure to return a bit scores zero. We define $\Adv_{\mathrm{HVE}}$ as the absolute difference in the probabilities of scoring one between $b = 0$ and $b = 1$. Both worlds count the same event, a valid run ending in $b'=1$. This full two-sided adaptive attribute-hiding game gives the client no decryption oracle. The holder knows the label $y$ of each key. Section~\ref{sec:obs-spec} discusses function privacy and numeric inner-product evaluation separately.

Returning to $100$ and $110$, the key $(1,*,0)$ uses no share from position~$2$. A label testing that position cannot accept both words. If legal, it must reject both. Thus changing the middle bit requires programming only the keys that use source~$2$, all of which satisfy the rejection condition.

\newpage
\begin{theorem}[Stateless $Q^0$ Full Attribute-Hiding HVE from Polynomial-Modulus Plain LWE]\label{thm:hve-main}
Under the ordinary polynomial-time plain decision-LWE assumption of Section~\ref{sec:params} (with strictly polynomial modulus $q$ and strictly polynomial modulus-to-noise ratio $q/\sigma$), the algorithms of Section~\ref{sec:scheme} achieve full two-sided adaptive attribute-hiding security for all HVE patterns of length $d$ and payload length $t$ in the standard model. The key issuer is stateless, and no query bound enters the public parameters, object lengths, algorithms, or LWE assumption. Specifically:
\begin{enumerate}
\item \emph{Matching correctness:} For fixed honestly generated parameters and key and any matching pair $(x,y)$, decryption recovers $m_{\rmin}$ except with negligible probability at most $\delta + z^2\delta^2$ over fresh encryption coins, with deterministic strict rounding margins on every reconstructed trial, including all preimage sampler fallbacks.
\item \emph{Nonmatching correctness:} In the conventional per-input sense over honest setup, key, and encryption coins, any nonmatching pair $(x,y)$ returns $\bot$ except with negligible false-match probability at most $3^{-n} + \delta + 2z^{14}\delta^2$ (Section~\ref{sec:correctness} also gives an optional enlarged-validation variant $V = t + \lambda + 4d$ yielding a uniform rejection bound across adaptively selected inputs after up to $Q$ key queries).
\item \emph{Adaptive security:} Every polynomial-time client issuing at most $Q$ key queries across both phases satisfies the explicit reduction bound~\eqref{eq:adv-total} against a single-instance ordinary decision-LWE distinguisher. The scheme uses no random oracle, common reference string, or proof system, and admits both the centered-binomial plain-LWE instantiation of Section~\ref{sec:params} and the discrete-Gaussian plain-LWE instantiation of Section~\ref{sec:gaussian}.
\end{enumerate}
\end{theorem}

The bound in~\eqref{eq:adv-total} uses the centered-binomial law of Section~\ref{sec:params}. For the full discrete-Gaussian law, the bound includes an additional $M_*(m+V)(2^{-n^2}+\delta)$ on the right, as shown in Section~\ref{sec:gaussian}.

More generally, one LWE source serves each coordinate and source~$0$ carries the payload. A key draws on exactly the sources $I=\{0\}\cup\{j:y_j\ne *\}$. This division alone does not isolate a coordinate. Even when source $i$ survives, it contributes to the test at a changing position $j$. We mask that contribution with a second summand from source $j$ for each ordered pair $(i,j)$. A short branching program evaluates each pair, and all paths into $j$ share the diagonal block $(j,j)$. Their lower-block corrections therefore enter the primary share together, \emph{before} we sample the single preimage under $A_j$ in~\eqref{eq:key-target}. Since a change of share can itself change a path, Section~\ref{sec:whole-trial} counts preimages jointly over a whole trial.

The exponents in Section~\ref{sec:params} establish asymptotic feasibility. They are too large for practical parameter selection.

\subsection{Summary of the switching obstruction for IPE}\label{sec:ipe-summary}

For the predicate $P_y(x)=[x\cdot y=0]$, a legal list can span $x^\perp$. Each switch in the aligned full-column-rank approach must preserve reconstruction on that list. Collectively, the switches must also account for the change at each label outside the hyperplane, even though the client never queries it. Section~\ref{sec:switch-model} makes this locality requirement explicit.

\begin{itemize}
\item \emph{Rank conflict and retries (Section~\ref{sec:switching-interface}).} Over any modulus $q$, an aligned reconstruction witness forces the row-space image index $h_M = q^k/|\calL|$ to satisfy $h_M \ge q$, with $h_M = q$ for the signed cycle. With regular independent starts, each attempt to solve the rank-deficient system succeeds with probability at most $(1+\delta)^{kV} q^{-nV}$.
\item \emph{Static cost (Theorem~\ref{thm:static-cost}).} Each type induces a rectangle contained in binary nonorthogonality. The known cover number~\cite[Lemma~6]{AAFG22} gives an exact cost of $2^d-1$. Conversely, a rejection cover with $L$ rectangles gives an $L$-coordinate HVE encoding for predicates with a universally accepted input. The zero-literal HVE subfamily anchored at $0^d$ needs just $d$ coordinates.
\item \emph{Randomized cost (Proposition~\ref{prop:capacity} and Theorems~\ref{thm:cost}\kern.32pt--\kern.32pt\ref{thm:poly-loci}).} In Section~\ref{sec:rand-capacity} we fix a prime $p$, put $N=p^d$ and sample a uniform nonzero $x$. Conditional on $x$, we make $u\ge1$ independent uniform draws with replacement from $x^\perp$ and sample $y^*$ independently and uniformly outside $x^\perp$. Equation~\eqref{eq:capacity-def} gives the exact probability that a rule covers $y^*$ while avoiding the list. For both tables and independent marks the maximum has order $\Theta_p(1/u+1/N)$. Positive residual $1-\epsilon-\gamma$ requires switch weight $\Omega_p((1-\epsilon-\gamma)\min\{u,N\})$. On binary inputs, a basis test for linear inactivity or a low-weight test for bounded-degree polynomial inactivity gives the bound $(1-\epsilon-\gamma)(2^d-1)$, with errors measured on the corresponding test.
\end{itemize}

\subsection{Related work and the role of common acceptances}\label{sec:related-work}

Two choices in Theorem~\ref{thm:hve-main} matter for comparison with earlier results. The client can choose the challenge in light of keys already issued, and can request the same common-accepting pattern in either phase. We allow any polynomial number of requests by a classical probabilistic polynomial-time client. The object sizes and the plain decision-LWE assumption are fixed independently of this number.

Boneh and Waters~\cite{BW07} introduced HVE for conjunctive queries, including encodings of subset and range queries. Katz, Sahai and Waters~\cite{KSW13} represented disjunctions and polynomial tests by inner products. In the pairing setting, Okamoto and Takashima~\cite{OT19} obtain adaptive security under the decisional linear assumption. The IPE instantiation in their Appendix~F.2, however, gives weak attribute hiding. On lattices, Agrawal, Freeman and Vaikuntanathan~\cite{AFV11} gave weakly attribute-hiding IPE for small fields from LWE. Wee's predicate encodings~\cite{Wee14} address adaptive security with a public index. The question here is what remains hidden from a key holder who can decrypt.

The distinction is especially relevant to the randomized sharing matrices in Lu's adaptive key-policy attribute-based encryption (KP-ABE)~\cite{Lu26}. In his conjunction example and Lemma~5.2 for $\NCone$, independent seeds allow short reconstruction witnesses. Correlated seeds give full column rank and uniform restrictions on rejecting inputs. The input tag exposes the attribute and Definition~3.2 requires every queried policy to reject it. The plain-LWE construction for $\NCone$ in Theorem~7.7 has $q,q/\sigma=2^{\Theta(\sqrt{\nu})}$ at LWE dimension $\nu$ (Appendix~A.1). The general-circuit result uses succinct LWE.

Wu and Peng~\cite{WP27} give adaptive $\NCone$ KP-ABE with public attributes and polynomial modulus. We draw on their paired noisy encodings, erasure guards, additive branching programs and whole-trial sampling. For conjunctions a signed cycle suffices. We prove its properties and the simulation estimates directly, without assuming either preprint's security theorem.

Hiding the attribute changes which keys the simulator can program. Among legal keys, only rejecting ones can use a source at a differing coordinate, or source~$0$ when the payloads differ. Removing these sources one at a time leaves every common-accepting key untouched. The argument only needs rejection on the original challenges, since a key might accept a word formed by splicing them together.

For a rejecting key the proof must reconcile two views of the same trial. The paired noisy bit encodings over $\Zring/(2q)$ have erasure guards at the boundaries and deterministic rounding margins for every choice of coins. In the middle of the four passes, the two sides encode complementary bits. For a key issued before the challenge we defer the side choices. For one issued afterwards, the undisclosed choices are still fresh. Both arguments give the same exact law for the orientation seen by the client.

Even after programming the parity, a simulator that lacks a trapdoor must answer all the key equations for the ordered-pair blocks $(D_{ijb,\nu}, B_{ijb,\nu}, D_{jjb,\nu})$. All incoming lower-block corrections meet at $(j,j)$. Counting joint inner-box preimages for the trial lets us fix the shares at the point where we need to determine these shifts.

Table~\ref{tab:comparison} separates the timing of the challenge from the restrictions on key requests. For example, a game can allow the client to choose both attributes after seeing keys while still requiring every issued key to reject both attributes.

\begin{table}[!ht]
\centering
\footnotesize
\setlength{\tabcolsep}{3pt}
\renewcommand{\arraystretch}{1.13}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llll@{}}
\toprule
Work & Functionality & Admissible keys or timing & Basis \\
\midrule
DCIP~\cite{DCIP11} & HVE & Adaptive, common matches & Pairings \\
GVW~\cite{GVW15} & Circuit PE & Selective, rejecting keys & Depth-dependent LWE \\
KW~\cite{KW18} & CCA compiler & One-sided PE & Generic \\
KNYY~\cite{KNYY20} & IPE & Adaptive, weak hiding & Large-modulus LWE \\
VB~\cite{VB23} & Predicate extension & Rejecting keys in App.~C & Generic \\
FFMV~\cite{FFMV24} & Multi-key PE & One-sided, unbounded & Subexponential LWE \\
FFMV~\cite{FFMV24} & Multi-input PE & One-sided, single key & Subexponential LWE \\
WWLW~\cite{WWLW25} & Circuit PE & Selective, bounded matches & LWE \\
CG~\cite{CG26} & Secret-key PE & Restricted common matches & LWE \\
CCM~\cite{CCM26} & All-circuit FE & Adaptive, equal outputs & Subexponential LWE \\
DDR~\cite{DDR26} & Predicate IPFE & Selective, bounded matches & Ring-LWE \\
Lu~\cite{Lu26} & $\NCone$ KP-ABE & Adaptive, public attribute & Large-modulus LWE \\
WP~\cite{WP27} & $\NCone$ KP-ABE & Adaptive, public attribute & Polynomial modulus \\
\midrule
\textbf{This work} & \textbf{Public-key HVE} & \textbf{Adaptive, full hiding} & \textbf{Polynomial modulus} \\
\bottomrule
\end{tabular*}
\caption{Security conditions for the constructions discussed here. Bounded matches limit authorized keys. The last two rows use polynomial-time hardness of plain decision-LWE with polynomial $q$ and $q/\sigma$, independently of the number of requests.}
\label{tab:comparison}
\end{table}

De Caro, Iovino and Persiano~\cite{DCIP11} allow polynomially many queries before and after the challenge under composite-order bilinear-group assumptions. Section~2 of their report treats predicate-only HVE. In the payload game of Appendix~G.1 a common match forces equal messages. The construction uses two dummy positions and sketches the payload extension in Appendix~G.2.

Gorbunov, Vaikuntanathan and Wee~\cite{GVW15} give selective simulation security for circuits of bounded depth and arbitrary polynomially many unauthorized keys. Their general depth parameters make both the modulus and its ratio to noise superpolynomial. Katsumata et al.~\cite{KNYY20} build adaptive payload-hiding IPE. Remark~2.9 of their report explains the upgrade to weak attribute hiding via lockable obfuscation with a subexponential LWE modulus. That guarantee excludes decrypting keys.

Koppula and Waters~\cite{KW18} start with one-sided CPA security. Their PE compiler uses randomness-decryptable ciphertexts. In their report, Definition~2.2 allows a decryption query on the challenge itself only for a predicate rejecting both attributes. Venema and Botros~\cite{VB23} use predicate extension for CCA security and signatures. In their attribute-hiding game~\cite[Appendix~C, Definition~24]{VB23}, every key in each phase must reject both attributes.

\goodbreak
Francati et al.~\cite{FFMV24} distinguish multi-key from multi-input conjunctions. Their adaptive LWE instantiations use subexponential hardness. The multi-key construction tolerates unbounded collusions in the one-sided game.

In the multi-input case the adversary receives one decryption key. Polynomial arity is allowed with secret encryption keys and no corruptions. The construction tolerating up to $n-1$ adaptive corruptions has constant arity $n$. The two-sided clauses of their generic Theorems~5--7 require an underlying two-sided PE scheme.

Wang et al.~\cite{WWLW25} bound authorized queries by $Q$ while allowing polynomially many unauthorized keys. Their expansion is linear in $Q$. They give selective simulation security and a semi-adaptive upgrade in Appendix~E of the report. In the latter game the client chooses the attribute after seeing the public key but before asking for keys. Both orders differ from choosing the challenge in response to keys already issued.

Dowerah, Dutta and Raza~\cite{DDR26} propose a public-key Ring-LWE construction. Their Theorem~4.2 gives selective simulation security for bounded authorized queries. Its predicate gates a numeric inner product of message and key vectors. For example, the gate may admit the query while the key reveals just one linear form of the message. This is distinct from testing whether the attribute itself is orthogonal to a label and releasing the whole payload on acceptance. Their adaptive result concerns ordinary IPFE.

Cheng and Goyal~\cite{CG26} give secret-key two-sided PE for compute-and-compare. Their report restricts the query history~\cite[Definition~9.1]{CG26}. Outside the all-rejecting case, messages must agree and every predicate must be distinct, use the same designated function $f$, and give the same answer on both attributes. Our HVE game permits a client to repeat a common-accepting wildcard key and then request a rejecting pattern. The equal-output test is applied to each request individually.

Champion, Cini and Malavolta~\cite{CCM26} propose adaptive public-key functional encryption for all polynomial-size circuits, with no setup bound on collusions (Theorem~4.1). Their game permits keys for circuits whose complete outputs agree on the two inputs. In particular, one could encode the HVE output by a validity bit and a padded payload and then request the corresponding circuit keys. Such a specialization retains the assumption of the general theorem.

The difference is quantitative. In their notation, Assumption~2.1 uses $q=d^8$ and discrete Gaussian errors of parameter $d$ at dimension $d$. For sufficiently large powers of four $d$, fixed $0<\rho<1$ and $B=\lfloor d^\rho\rfloor$, tests of size $2^B$ must have advantage at most $2^{-B}$. The modulus is polynomial, but the required hardness extends to subexponential tests, well beyond the polynomial-time tests considered here.

\clearpage
\noindent\textbf{\large Part I: Stateless \texorpdfstring{F\kern.05em u}{Fu}ll Attribute-Hiding Hidden Vector Encryption}
\vspace{-0.4em}

\section{Parameters, Assumption, and Elementary Estimates}\label{sec:params}

The modulus leaves room for rounding after all path contributions have been added. Only the dimension and the two input lengths enter the parameters. All logarithms are base~$2$, and we write $\up(a) = 2^{\lceil \log a \rceil}$. With LWE dimension $n \ge 2$, define
\begin{equation}\label{eq:params}
\begin{aligned}
 T&=\up(2^{14}+n+d+t+2),& h&=\log T,& z&=T^4,\\
 q&=3^{64h},& w&=\lceil\log q\rceil,& g&=nw,\\
 m_0&=24g,& m&=25g,& \ell&=1+m+w,\\
 \lambda&=4g,& J&=4\lambda,& V&=t+\lambda,\\
 B&=n^2,& D&=2(m+1)B+1,& \Delta&=(q-1)/2,\\
 S&=z^{12},& W_0&=z^4,& \delta&=2^{-\lambda}.
\end{aligned}
\end{equation}
Throughout Part~I, let $R = \Zring/q\Zring$. Vectors encoding secrets, samples, or errors are row vectors. Short matrices have integer entries and are reduced modulo~$q$ in ring equations. All finite strings use fixed sizes, least nonnegative residues, least significant bit first, and index order, with the payload source~$0$ first. Noncanonical encodings and trailing data are rejected.

\paragraph{Plain decision-LWE assumption.}
The public matrix and secret are independent and uniform, with $[A \mid U] \in R^{n \times (m+V)}$ and $s \in R^{1 \times n}$. The second component of the challenge is either $s[A \mid U] + (e, e_*)$ or an independent uniform row in $R^{1 \times (m+V)}$. Each entry of $(e, e_*)$ is an independent sum of $n^2$ differences of two independent fair bits; thus every error entry has deterministic magnitude at most $B = n^2$, mean zero, and variance $n^2/2$ (standard deviation $\sigma = n/\sqrt{2}$), since each difference of two fair bits has variance $1/2$. The assumption states that every classical probabilistic polynomial-time algorithm has negligible absolute distinguishing advantage between these two distributions. By independence of columns, any prefix of columns satisfies its own ordinary decision-LWE law. Section~\ref{sec:gaussian} provides an alternative instantiation using discrete Gaussian errors of width $\Theta(n)$ at the same polynomial modulus $q$. No auxiliary short matrix or correlated public hint is supplied.

\paragraph{Size inequalities and slack.}
Since $2^{96} < 3^{64} < 2^{102}$, we have $96h < w \le 102h$ and $z^{24} < q < T^{102}$. Because $T < 2(2^{14} + n + d + t + 2)$, both $q$ and the modulus-to-noise ratio $q/(n/\sqrt{2})$ (as well as $q/B$) are strictly polynomial in $(n, d, t)$. We repeatedly use the bounds
\[
 \max(2(d+1), 2g, m, \ell, J, V, B) \le z, \qquad D \le 5z^2, \qquad z^{20}\delta < 1/16.
\]
Indeed, $h \ge 15$, $h \le T$, each quantity in the maximum is at most $3000T^2 < T^4 = z$, and $\lambda = 4nw > 768h$. The ciphertext comprises
\[
 H = (d+1)^2 J \ell g
\]
scalar positions in the ordered-pair blocks and $\Gamma = (2d+1)J$ potential input slots, of which $(d+1)J$ are transmitted. In particular, $H \le z^5$ and $\Gamma \le z^2$.

\paragraph{Range sampling and total variation.}
Except where noted, proofs first work with exact uniform distributions. In implemented algorithms, sampling a uniform integer in $[0, b-1]$ draws up to $2\lambda$ independent strings of $\lceil \log b \rceil$ fair bits, returns the first string representing an integer strictly below $b$, and falls back to zero on exhaustion (for $b = 1$, return zero). Each attempt succeeds with probability at least $1/2$ and is exact uniform conditional on success, so the statistical distance from exact uniform is at most $\delta^2$ per draw. Powers of two use direct fair bits. All disclosed ranges are checked.

For finite probability distributions, total variation distance ($\TV$) is half the sum of absolute pointwise probability differences, which equals the maximum event discrepancy (attained by collecting the positive differences). Coupling the common mass at every point and pairing disjoint residuals achieves disagreement probability equal to $\TV$; conversely, any coupling upper-bounds event discrepancies by its disagreement probability. Applying a common randomized map cannot increase $\TV$, and in an adaptive process one may couple successive choices whenever histories still coincide and sum the conditional failure bounds. This justifies every replacement of conditional laws below.

\section{Input Strings and Cyclic Shares}\label{sec:shares}

A successful trial needs a short reconstruction vector, while a programmed trial needs full column rank. A cycle of signs gives both possibilities, according to the parity of its reads. We index positions by $0, \ldots, d$, with $x_0 = y_0 = 0$ acting as a mandatory dummy literal. For a key label $y \in \{0,1,*\}^d$, define its active index set
\[
 I = \{0\} \cup \{j \in \{1,\ldots,d\} : y_j \ne *\}, \qquad k = |I|,
\]
ordered increasingly in cyclic order, with $\nextpos(j)$ denoting the cyclic successor of $j$ in $I$. At position~$0$ the only possible value is~$0$. The scheme runs $J$ independent trials. In each trial, an input string $t_j$ at position $j$ consists of an independent fair bit $c \in \{0,1\}$, a uniform binary column $r_c \in \{0,1\}^m$, and a uniform offset $h_c \in R$ encoded in $w$ bits, for a total bit length of $\ell = 1 + m + w$. The placement of input strings in a ciphertext reveals only the position and trial index. In proofs, an independent hidden input string is sampled for \emph{each possible value} $b$ of each position ($b = 0$ for $j = 0$, $b \in \{0,1\}$ for $j > 0$), while encryption transmits only the string at $b = x_j$.

In each trial and at each $j \in I$, an honest key draws two independent uniform pairs
\[
 (v_l, b_l) \in R^{1 \times m} \times \Zring/(2q), \qquad l \in \{0,1\}.
\]
Given an input string $t_j = (c, r_c, h_c)$, compute the least nonnegative residue $a = b_c - 2(v_c r_c + h_c) \pmod{2q}$, read the bit $z_j = \lfloor a/q \rfloor \in \{0,1\}$, and flag an erasure unless
\begin{equation}\label{eq:erasure}
 a \in [D, q-1-D] \cup [q+D, 2q-1-D],
\end{equation}
where intervals are inclusive. Doubling an element of $R = \Zring/q\Zring$ into $\Zring/(2q)$ is well defined.

The $2k \times k$ integer sharing matrix $M$ acts on a column vector $\alpha = (\alpha_j)_{j \in I}$ via the left-hand sides of
\begin{equation}\label{eq:cycle-matrix}
 \alpha_{\nextpos(j)} - (-1)^{z_j}\alpha_j = 0, \qquad [j\text{ erased}]\,\alpha_j = 0, \qquad j \in I.
\end{equation}
List the $k$ cyclic rows before the $k$ diagonal erasure rows; when $k = 1$, combine the repeated coefficients on the single cyclic row ($1 - (-1)^{z_0}$). Column $j$ of $M$ depends only on the read at position $j$.

\newpage

\begin{lemma}[Reconstruction and $\Fthree$ Rank of the Signed Cycle]\label{lem:cycle}
Consider the matrix $M$ defined by~\eqref{eq:cycle-matrix}.
\begin{enumerate}
\item If no $j \in I$ is erased and $\bigoplus_{j \in I} z_j = 0$, then setting $\alpha_0 = 1$ and propagating $\alpha_{\nextpos(j)} = (-1)^{z_j}\alpha_j$ around $I$ yields an integer vector $\alpha \in \{-1, 1\}^k$ satisfying $M\alpha = 0$ and $\alpha_0 = 1$.
\item If at least one $j \in I$ is erased or $\bigoplus_{j \in I} z_j = 1$, then $M$ has full column rank $k$ over $\Fthree$.
\end{enumerate}
\end{lemma}

\begin{proof}
In the first case, the product of $(-1)^{z_j}$ around the cycle equals~$1$, so propagation closes consistently with $\alpha_0 = 1$ and all entries in $\{-1,1\}$, annihilating every cyclic row (and all erasure rows are zero). In the second case, let $M\alpha \equiv 0 \pmod{3}$. Any single erasure sets that coordinate to $0 \pmod{3}$, and the cyclic equations propagate $0$ to every coordinate in $I$. Absent erasures, odd XOR yields $\alpha_0 \equiv -\alpha_0 \pmod{3}$, i.e., $2\alpha_0 \equiv 0 \pmod{3}$, forcing $\alpha_0 \equiv 0 \pmod{3}$ and hence $\alpha \equiv 0 \pmod{3}$ (including for $k = 1$, where the single cyclic entry is $2$).
\end{proof}

\section{Public Matrices, Short Preimages, and \texorpdfstring{T\kern.045em w}{Tw}o-Source Paths}\label{sec:matrices}

To realize the cyclic shares, each source must supply short preimages of the targets computed along its paths. We first describe the matrices that make this possible. Let $G = I_n \otimes (1, 2, \ldots, 2^{w-1}) \in R^{n \times g}$, and let $\dig(Y)$ stack the binary digit columns of the entries of $Y$ so that $G\dig(Y) = Y$. For two vertically stacked blocks, use the stacked digit representation with $\diag(G, G)$. For each source $i \in \{0,\ldots,d\}$, independently sample uniform $A_{i,0} \in R^{n \times m_0}$ and uniform binary $P_i \in \{0,1\}^{m_0 \times g}$, and define
\begin{equation}\label{eq:trapdoor}
 A_i = [\,A_{i,0} \mid G - A_{i,0}P_i\,], \qquad
 T_i = \binom{P_i}{I_g}, \qquad
 A_i T_i = G.
\end{equation}

\subsection{Three counting estimates}\label{sec:counting}

For a uniform matrix $F \in R^{n \times a}$, let $d(F)$ be the $\TV$ distance from uniform of $Fb$ conditional on $F$, where $b \in \{0,1\}^a$ is uniform binary. Then
\begin{equation}\label{eq:lhl}
 \mathbb{E}[d(F)] \le \tfrac{1}{2}\sqrt{q^n / 2^a}.
\end{equation}
Indeed, any two distinct binary vectors $b, b'$ differ by $\pm 1$ (a unit in $R$) at some coordinate; conditioning on the other columns gives collision probability $\Pr_F[Fb = Fb'] = q^{-n}$. The expected conditional sum of squared output masses counts collisions of two independent inputs and is at most $q^{-n} + 2^{-a}$; subtracting $q^{-n}$ gives the mean squared $\ell_2$ distance from uniform. Since $(\sum_{i=1}^l |v_i|)^2 \le l \sum_{i=1}^l |v_i|^2$ (by expanding pairwise squared differences), applying Cauchy--Schwarz to the output probabilities minus $q^{-n}$ and using nonnegative variance over $F$ yields~\eqref{eq:lhl}. Applying~\eqref{eq:lhl} conditional on $A_{i,0}$ to each column of $P_i$ in turn shows that the marginal law of $A_i$ in~\eqref{eq:trapdoor} is within $g \, 2^{-23g/2}/2 \le \delta$ of uniform (shifting by $G$ preserves uniformity).

Call a matrix $F \in R^{n \times a}$ \emph{regular} if $q^n d(F) \le \delta$. For $a \ge 24g$, Markov's inequality bounds the probability that a uniform $F$ fails to be regular by $2^{g - 23g/2}\delta^{-1}/2 \le \delta$. On any regular matrix $F$, every target $u \in R^n$ receives probability mass in $q^{-n}[1-\delta, 1+\delta]$ for $b$ uniform in \emph{any} translate of an integer box with even side length. Such a box partitions into translates of the binary cube, so the pointwise bound survives averaging over the cubes.

Third, for uniform $A \in R^{n \times m}$ and any independent fixed row $e \in R^{1 \times m}$, the joint law of $(A, Ab, eb)$ for uniform binary $b \in \{0,1\}^m$ is within $\delta$ in $\TV$ of $(A, U', eb)$, where $U' \in R^n$ is independent uniform. Indeed, condition on each nonempty fiber $\{b : eb = j\}$ of size $N_j > 0$ in $R$. The same collision proof on that fiber yields expected distance at most $\tfrac{1}{2}\sqrt{q^n/N_j}$. Weighting by $N_j / 2^m$ and applying Cauchy--Schwarz gives $\sum_j \sqrt{N_j} \le \sqrt{q \, 2^m}$, hence total cost at most $\tfrac{1}{2}\sqrt{q^{n+1}/2^m} \le \delta$. When $e$ itself is uniform and independent of $A$, applying~\eqref{eq:lhl} to the stacked uniform matrix $\binom{A}{e}$ shows that \emph{both} products $(Ab, eb)$ can instead be replaced by independent uniform values while retaining $(A, e)$, with the same bound $\delta$. For multiple independent binary columns sharing the same matrix and row, condition on $(A, e)$, add the conditional bounds, and average; no worst-case bound over every fixed matrix is assumed.

\subsection{Actual preimage sampler}\label{sec:sampler}

Let $O = [0, S-1]$ and $L = [W_0, S-1-W_0]$. To sample a short preimage of a column $Y \in R^n$ under $A_i$ using trapdoor $T_i$, repeat up to $\lambda$ times:
\[
 b \gets O^m, \qquad a' = b + T_i \dig(Y - A_i b).
\]
Return the first $a' \in L^m$, or the final iterate $a'$ upon exhausting all $\lambda$ attempts. In every execution, including the fallback, $A_i a' = Y$ and $|a'_r| \le 2S$ for every coordinate $r$.

For every inner solution $a' \in L^m$ with $A_i a' = Y$, there are \emph{exactly} $q^n$ outer starts $b \in O^m$ producing $a'$, namely $b = a' - T_i \dig(v)$ as $v$ ranges over $R^n$. Every shift entry of $T_i \dig(v)$ lies in $[0, g] \subseteq [0, W_0]$, so $b \in O^m$; moreover $Y - A_i b = A_i T_i \dig(v) = v$, showing that these $q^n$ starts are distinct and exhaustive. Consequently, conditional on success, the sampler outputs the exact uniform distribution on the inner fiber $\{a' \in L^m : A_i a' = Y\}$. On a regular matrix $A_i$, the per-attempt acceptance probability is at least
\[
 (1-\delta)(1 - 2W_0/S)^m \ge (1-\delta)(1 - 2mW_0/S) > 1/2,
\]
using $(1-a)^r \ge 1 - ra$ for $0 \le a \le 1$. Thus the $\lambda$-capped sampler is within $\delta = 2^{-\lambda}$ in $\TV$ of the uniform inner fiber. Columns are sampled with independent starts.

\subsection{The two-source computation}\label{sec:two-source}

In an off-diagonal pair, the second source masks the dependence of the first on the tested position. The same diagonal block will serve all pairs ending there. For each trial, each bit index $\nu \in \{1,\ldots,\ell\}$, every ordered pair $(i, j) \in \{0,\ldots,d\}^2$, and each possible value $b$ of \emph{position $j$} ($b = 0$ if $j = 0$, $b \in \{0,1\}$ if $j > 0$), sample independent uniform public matrices $D_{ijb,\nu} \in R^{n \times g}$, and also $B_{ijb,\nu} \in R^{n \times g}$ whenever $i \ne j$. Suppressing trial indices, set $\calD_{jjb,\nu} = D_{jjb,\nu}$ and $\calG_{jj} = G$ on the diagonal $i = j$, and for $i \ne j$ define
\begin{equation}\label{eq:two-source-block}
 \calD_{ijb,\nu} =
 \begin{pmatrix} D_{ijb,\nu} & 0 \\ B_{ijb,\nu} & D_{jjb,\nu} \end{pmatrix},
 \qquad
 \calG_{ij} = \begin{pmatrix} G & 0 \\ 0 & G \end{pmatrix}.
\end{equation}
Notice that the diagonal block $D_{jjb,\nu}$ is \emph{reused} inside every incoming off-diagonal block $(i,j)$. Write $\calX_{ijb}(t_j)$ for the horizontal concatenation over $\nu = 1,\ldots,\ell$ of $\calD_{ijb,\nu} - t_{j,\nu}\calG_{ij}$.

In each key trial, each active source $i \in I$ draws $2k$ independent uniform share matrices $W_{i,a} \in R^{n \times V}$ ($a = 1,\ldots,2k$). For a read $t_j$ at position $j \in I$, set
\[
 H_{ij}(t_j) = \sum_{a=1}^{2k} M_{aj}(t_j) W_{i,a} \in R^{n \times V}.
\]
For every pair $(i, j) \in I^2$, key generation computes a root matrix $Y_{ij}$ \emph{without} knowing $t_j$, using $b = y_j$. Its terminal target $\calH_{ij}(t_j)$ is $H_{jj}(t_j)$ when $i = j$ and $\binom{H_{ij}(t_j)}{0}$ when $i \ne j$. Given $t_j$, a decryptor deterministically computes a short binary path matrix $E_{ij}$ satisfying
\begin{equation}\label{eq:path-identity}
 Y_{ij} = \calH_{ij}(t_j) + \calX_{ij,y_j}(t_j) E_{ij},
 \qquad \|E_{ij}\|_1 \le 2g\ell,
\end{equation}
where $\|\cdot\|_1$ denotes the maximum absolute column sum.

To construct $Y_{ij}$ and $E_{ij}$, scan the bits of $t_j$ in order: first the side bit $c$, then the $m$ bits of $r_c$, and finally the $w$ bits of $h_c$. Maintain the state $(c, \text{running residue} \bmod 2q)$ initialized to $(c, b_c)$ after layer~$1$, subtracting $2v_{c,j'}$ on bit~$1$ of $r_{c,j'}$ and subtracting $2 \cdot 2^{j'}$ on bit~$1$ of $h_{c,j'}$ (reducing powers modulo $q$). The current layer determines the bit index $\nu$, and at most $4q + 1$ reachable states suffice per layer. At the terminal layer $\ell$, equations~\eqref{eq:erasure}--\eqref{eq:cycle-matrix} determine the read $(z_j, [j\text{ erased}])$ and therefore the entire target $\calH_{ij}$. Assign each terminal state its target matrix and work backwards from layer $\ell$ to layer~$0$: for a parent state with child matrices $Y_0, Y_1$, set
\[
 F = \dig(Y_1 - Y_0), \qquad Y = Y_0 + \calD_{ij,y_j,\nu} F.
\]
Then for either bit $t_{j,\nu} \in \{0,1\}$,
\[
 Y - Y_{t_{j,\nu}} = (\calD_{ij,y_j,\nu} - t_{j,\nu}\calG_{ij}) F.
\]
Telescoping along the unique evaluation path determined by $t_j$ yields~\eqref{eq:path-identity} with $E_{ij}$ equal to the vertical stack of the path's digit matrices $F$. Each layer contributes at most $2g$ ones per column of $E_{ij}$, so $\|E_{ij}\|_1 \le 2g\ell$. Because $q$ is polynomial, the layered state graph and backwards pass run in polynomial time.

\section{The Hidden Vector Encryption Scheme}\label{sec:scheme}
A key needs preimages only for pairs of active positions. The ciphertext must accommodate every pattern and so includes blocks for all ordered pairs.
\paragraph{Setup.}
Publish the public bounds $(n, d, t)$ and derived parameters~\eqref{eq:params}, the matrices $A_i$ from~\eqref{eq:trapdoor} for $i = 0,\ldots,d$, and all independent public blocks $D_{ijb,\nu}, B_{ijb,\nu}$ of Section~\ref{sec:two-source}. Publish further independent uniform matrices $U \in R^{n \times V}$ and $F_{j,b} \in R^{n \times V}$ for $j \in \{1,\ldots,d\}$ and $b \in \{0,1\}$. Write $F_{0,0} = U$. The master secret key consists of the trapdoors $(P_0,\ldots,P_d)$ together with access to the public key.

\paragraph{Key Generation.}
Each invocation uses an independent random tape. Given label $y \in \{0,1,*\}^d$, include $y$ in the key. In each trial $1,\ldots,J$, sample independent uniform pairs $(v_l, b_l)$ from Section~\ref{sec:shares} for every $j \in I$ and independent uniform matrices $W_{i,a} \in R^{n \times V}$ ($a = 1,\ldots,2k$) for every $i \in I$, and include them in the key. Compute the root matrices $Y_{ij}$ of~\eqref{eq:path-identity}. Write $Y_{ij}^{[i]} \in R^{n \times V}$ for the primary (top) block of $Y_{ij}$ and $Y_{ij}^{[j]} \in R^{n \times V}$ for the secondary (bottom) block when $i \ne j$. For each pair $(a, j) \in I^2$, form the single aggregated $n \times V$ target
\begin{equation}\label{eq:key-target}
 P_{a,j}^{\rmtar} = Y_{aj}^{[a]}
   + [a = j]\sum_{i \in I \setminus \{j\}} Y_{ij}^{[j]}
   + [j = 0] F_{a, y_a}.
\end{equation}
Using the preimage sampler of Section~\ref{sec:sampler} columnwise under $A_a$, sample a short matrix $K_{a,j} \in \Zring^{m \times V}$ satisfying $A_a K_{a,j} = P_{a,j}^{\rmtar}$, and include all $K_{a,j}$ in the key. In particular, there is \emph{one} diagonal preimage $K_{j,j}$ absorbing all incoming lower-block roots $Y_{ij}^{[j]}$ at position~$j$.

\paragraph{Encryption.}
Write $\lambda_{\mathrm{val}}=\lambda$ in the basic scheme and $\lambda_{\mathrm{val}}=\lambda+4d$ for simultaneous rejection. In either case $V=t+\lambda_{\mathrm{val}}$. This choice of $V$ applies to all matrix dimensions, the object lengths and the $m+V$ columns of the LWE assumption. The retry cap $\lambda$, number of trials $J$ and $\delta$ are unchanged.
Given $(x, m_{\rmin}) \in \{0,1\}^d \times \{0,1\}^t$, sample fresh input strings $t_j$ ($j = 0,\ldots,d$) per trial as in Section~\ref{sec:shares}. For each source $i \in \{0,\ldots,d\}$, independently draw $(s_i, e_i)$ as the secret and first $m$ error entries of the LWE distribution in Section~\ref{sec:params}. Write $[Z]_i = s_i Z + e_i R'$, where \emph{every} occurrence of $[\cdot]_i$ uses a fresh independent private binary matrix $R'$ of the matching column width (including for shifted matrices). Draw an independent error row $e_* \in \Zring^{1 \times V}$ as in Section~\ref{sec:params}. Publish all trial input strings $\{t_j\}$ and
\begin{equation}\label{eq:ciphertext}
\begin{aligned}
 c_i &= s_i A_i + e_i && (0 \le i \le d),\\
 C_{jj,\nu} &= [D_{jj,x_j,\nu} - t_{j,\nu}G]_j && (0 \le j \le d),\\
 C_{ij,\nu} &= [D_{ij,x_j,\nu} - t_{j,\nu}G]_i + [B_{ij,x_j,\nu}]_j && (i \ne j),\\
 f_j &= [F_{j,x_j}]_j && (1 \le j \le d),\\
 c_* &= s_0 U + e_* + \Delta(0^{\lambda_{\mathrm{val}}}, m_{\rmin}).
\end{aligned}
\end{equation}
Only the $C$ blocks and input strings carry trial indices. Neither $x$, nor any label selection, nor any private binary matrix $R'$ is transmitted; every ciphertext has an identical layout.

\paragraph{Decryption.}
Given a key for $y$ and a ciphertext, evaluate the reads~\eqref{eq:erasure} at all active positions $j \in I$ (including $j = 0$) in each trial. Select the first trial with no erasure in $I$ and even XOR $\bigoplus_{j \in I} z_j = 0$, or return $\bot$ if no such trial exists. Form the sign vector $\alpha \in \{-1,1\}^k$ from Lemma~\ref{lem:cycle} with $\alpha_0 = 1$. Let $\calC_{ij}$ concatenate over $\nu = 1,\ldots,\ell$ the single block $C_{jj,\nu}$ when $i = j$, and the pair $(C_{ij,\nu}, C_{jj,\nu})$ when $i \ne j$. Recompute the short paths $E_{ij}$ of~\eqref{eq:path-identity} on the received strings using $b = y_j$, and compute
\begin{equation}\label{eq:decrypt}
\begin{aligned}
 Z_{\rmrec}
 &= \sum_{j \in I} \alpha_j \left(\sum_{a \in I} c_a K_{a,j}
                         - \sum_{i \in I} \calC_{ij} E_{ij}\right),\\
 v_{\rmout} &= c_* + \sum_{j \in I \setminus \{0\}} f_j - Z_{\rmrec}.
\end{aligned}
\end{equation}
The decoding radius is $b_{\rmdec} = 5z^{16}$. Decryption requires circular distance modulo $q$ at most $b_{\rmdec}$ from $0$ in each of the first $\lambda_{\mathrm{val}}$ entries of $v_{\rmout}$, and circular distance at most $b_{\rmdec}$ from either $0$ or $\Delta$ in each of the last $t$ entries, decoding $0$ or $1$ accordingly. Return $\bot$ if any check fails. (Here circular distance to $0$ is $\min\{r, q-r\}$ for least residue $r \in [0, q-1]$.)

\section{Correctness and False-Match Analysis}\label{sec:correctness}
On a match, the first good trial cancels the shares and leaves only the payload and a bounded error. On a mismatch, a public matrix absent from the key supplies the randomness in the validation test.
\paragraph{Matching decryption.}
Suppose $y$ accepts $x$, so $y_j = x_j$ for every $j \in I$, and a good trial is found. Then the noiseless part of $\calC_{ij}$ equals $s_j \calX_{jj,y_j}(t_j)$ for $i = j$ and $(s_i, s_j)\calX_{ij,y_j}(t_j)$ for $i \ne j$. Substituting~\eqref{eq:path-identity} and~\eqref{eq:key-target} into~\eqref{eq:decrypt}, the noiseless portion of the inner parenthesized difference at position $j \in I$ equals
\[
 \sum_{a \in I} s_a P_{a,j}^{\rmtar}
 - \sum_{i \in I} \bigl(s_i Y_{ij}^{[i]} + [i \ne j] s_j Y_{ij}^{[j]} - s_i H_{ij}(t_j)\bigr)
 = \sum_{i \in I} s_i H_{ij}(t_j) + [j = 0]\sum_{a \in I} s_a F_{a, y_a}.
\]
Summing against $\alpha_j$ cancels the first term identically because $\sum_{j \in I} M_{aj}\alpha_j = 0$ for every row $a$, while $\alpha_0 = 1$ retains $\sum_{a \in I} s_a F_{a,y_a} = s_0 U + \sum_{j \in I \setminus \{0\}} s_j F_{j, x_j}$. Thus the noiseless part of $v_{\rmout}$ is precisely $\Delta(0^{\lambda_{\mathrm{val}}}, m_{\rmin})$.

For the error magnitude, every bracket $[\cdot]_i$ has scalar noise bounded by $mB$, and each entry of $e_a K_{a,j}$ has magnitude at most $2mBS$ (even on preimage sampler fallbacks). For each ordered pair $(i,j) \in I^2$, each scalar entry of $\calC_{ij}$ has noise at most $2mB$, multiplied by a path $E_{ij}$ of column $\ell_1$-norm at most $2g\ell$. Summing over $k = |I| \le d+1$ gives the deterministic all-coins scalar noise bound
\begin{equation}\label{eq:noise-budget}
 B + kmB + k^2(2mBS + 4mBg\ell)
 \le z + z^3 + 2z^{16} + 4z^6 \le 5z^{16} = b_{\rmdec}, \qquad
 8 b_{\rmdec} < q.
\end{equation}
Because the cyclic separation between $0$ and $\Delta = (q-1)/2$ exceeds $2b_{\rmdec}$, the two decoding intervals are strictly disjoint and every reconstructed trial recovers $m_{\rmin}$ with zero rounding error.

To bound the probability of failing to find a good trial, fix even the paired masks $(v_l, b_l)$ of an honest key. Conditional on $(c, r_c)$, a uniform offset $h_c \in R$ makes the residue $a = b_c - 2(v_c r_c + h_c) \pmod{2q}$ uniform on one parity class of $q$ points in $\Zring/(2q)$. Because $q$ is odd, the bit $z_j = \lfloor a/q \rfloor$ is within $1/(2q)$ of fair, and the erasure probability is at most $4D/q$ by counting the excluded boundary residues in~\eqref{eq:erasure}. Positions are independent. Coupling to independent fair bits and union-bounding erasures, the failure probability of a single trial is at most $1/2 + k(4D+1)/q \le 3/4$ (since $k \ge 1$ makes the fair XOR balanced). Across $J = 4\lambda$ independent trials, the probability of no good trial is at most $(3/4)^J \le \delta$ (as $(3/4)^4 < 1/2$). Replacing exact offset draws by capped draws adds at most $z^2\delta^2$.

\paragraph{Nonmatching rejection (conventional per-input correctness).}
Fix $(x, y)$ with a specified mismatch $j > 0$, so $y_j \ne *$ and $x_j \ne y_j$. If no good trial occurs, decryption already returns $\bot$. Otherwise, the trial index and all key components depend on no $F_{j, x_j}$ matrix: in particular, $F_{j, x_j}$ does not enter~\eqref{eq:key-target}. In the exact-draw experiment, $F_{j, x_j}$ is independent uniform given everything else (including encryption's private binary matrices). Except with probability $3^{-n}$, the uniform secret $s_j \in R^{1 \times n}$ has at least one coordinate coprime to~$3$, which is a unit in $R$. Conditional on all other coins, the first $\lambda$ coordinates of $s_j F_{j, x_j}$ are then independent uniform in $R$, so they pass the validation check in~\eqref{eq:decrypt} with probability at most $((2b_{\rmdec}+1)/q)^\lambda \le \delta$. Hence the false-match probability is at most $3^{-n} + \delta$ under exact draws; for one setup, key, and encryption, range caps add at most $2z^{14}\delta^2$ by the budget in Section~\ref{sec:full-reduction}.

\paragraph{Optional uniform rejection guarantee for adaptive input selection.}
To allow adaptive choice of the input, we enlarge the validation width to $\lambda_{\mathrm{val}}=\lambda+4d$. Before any input is chosen, we assign an independent capped issuance tape to each label $y\in\{0,1,*\}^d$ and ordinal $1,\ldots,Q$. This conceptual table realizes any adaptive history of at most $Q$ requests. Couple only setup and one independent fresh encryption tape to exact range draws. The table stays capped in both experiments. By Section~\ref{sec:full-reduction} the coupling costs at most $z^{14}\delta^2$, since these draws use just the query-independent part of the budget.

Except with probability at most $(d+1)q^{-n}$, every secret $s_i$ is nonzero. Fix a mismatching pair and ordinal. The key and trial selection still omit $F_{j,x_j}$ at a mismatch $j$. After fixing the other coins for this triple, each column of $s_jF_{j,x_j}$ is independently uniform in a subgroup of order $b\ge3$. Indeed, factor out the smallest common power of~$3$ from the entries of $s_j$. The remaining row has a unit entry. Subgroup elements are spaced by $q/b$, so a translated validation interval contains at most $1+2b_{\rmdec}b/q$ of them. Its probability is at most $1/3+2b_{\rmdec}/q<1/2$. The validation coordinates are independent of the payload. A union bound over the $6^dQ$ triples gives total failure probability at most
\[
 (d+1)q^{-n}+6^dQ\,2^{-\lambda_{\mathrm{val}}}+z^{14}\delta^2 .
\]
This argument takes the union before any adaptive selection. It never conditions on the other keys in the table.

\section{Four-Pass Deferred-Choice Programming}\label{sec:programming}

A rejecting pattern disagrees with the challenge word at some position. The ciphertext will therefore reveal only a proper subset of the strings used by that key. The undisclosed slot lets us impose odd parity in every trial, even for a key issued before the word is known. We analyze exact uniform range draws first, retaining the $\lambda$-attempt cap of the preimage sampler. Section~\ref{sec:full-reduction} accounts for capped range draws.

In the proof alone, setup samples an independent hidden state for every potential input slot $(j, b, \text{trial})$, covering both values $b \in \{0,1\}$ whenever $j > 0$ (and $b = 0$ for $j = 0$). For each side $l \in \{0,1\}$, independently draw
\[
 L_l \gets R^{n \times m}, \qquad r_l \gets \{0,1\}^m, \qquad h_l \gets R, \qquad u_l = L_l r_l.
\]
Each slot has an independent fair side bit $c \in \{0,1\}$ and input string $(c, r_c, h_c)$. Only the string at $b = x_j$ is sent in the challenge ciphertext; state is reused across queries only in the security proof.

To encode a prescribed bit $z_l \in \{0,1\}$ on side $l$ of a slot, sample a fresh ordinary noisy LWE row $(s, e, e')$ from Section~\ref{sec:params} (with independent coins even between sides $l = 0, 1$) and set
\begin{equation}\label{eq:paired-encode}
 v_l = s L_l + e, \qquad
 b_l = 2(s u_l + e' + h_l) + a' + d' + q z_l \pmod{2q},
\end{equation}
where $a'$ is uniform in $[0, q-1]$ and $d' \in \{0,1\}$ is an independent fair bit.

To generate a \emph{programmed} key for label $y$, in each trial draw a uniform bit vector $Z \in \{0,1\}^I$ subject to \emph{odd} XOR ($\bigoplus_{j \in I} Z_j = 1$), and at every slot $(j, y_j)$ encode the \emph{same} bit $Z_j$ on both sides $l = 0, 1$ using~\eqref{eq:paired-encode}. Sampling all but the last coordinate freely and fixing the last by parity ensures that on every strict subset $S \subsetneq I$, the restriction $Z|_S$ is uniform over $\{0,1\}^S$ (for $k - |S| \ge 1$ free positions there are $2^{k - |S| - 1}$ completions of any prescribed $|S|$-tuple; this covers $k = 1$ with $S = \varnothing$). Evaluating the read~\eqref{eq:erasure} on the complete slot string $(c, r_c, h_c)$---including at slots never sent in the ciphertext---yields residue
\[
 q z_c + a' + d' + 2(e' - e r_c) \pmod{2q}.
\]
The perturbation $d' + 2(e' - e r_c)$ has magnitude at most $D$, so it cannot move $q z_c + a'$ into the retained interior~\eqref{eq:erasure} of the opposite half-interval. Therefore every unflagged read equals $z_c$. Lemma~\ref{lem:cycle} now applies in both cases. Either an erasure occurs or all reads succeed with odd parity. In \emph{every} trial and for \emph{every} hidden state, $M$ therefore has full column rank modulo~$3$, with no exceptional event.

\subsection{Local four-pass schedule for one source}\label{sec:four-pass}

Fix a challenge bit $b_{\mathrm{ch}} \in \{0,1\}$ and a source $a \in \{0,\ldots,d\}$. We multiply the score for $b'=1$ by the indicator that the challenge pair $(x^0, m^0), (x^1, m^1)$ requires a change at $a$. On this event, Section~\ref{sec:full-reduction} shows that every legal key with $a \in I$ rejects $x^{b_{\mathrm{ch}}}$. Earlier requests are checked for legality when the challenge arrives. Keys omitting source~$a$ remain real. Both experiments retain all trapdoors $P_0,\ldots,P_d$. The argument applies to either ciphertext rule, before or after removing source~$a$. Previously removed components stay uniform and the selected strings $t_j$ are transmitted even at removed positions.

The hybrids program the keys with $a \in I$ in chronological order, one key at a time. At the target query index $i$, earlier relevant queries already use programmed masks and later ones use real uniform masks. Hidden strings can be sampled at setup even in the all-real experiment, since real keys never consult them. All other key fields are generated from the masks, public data, and real trapdoors without using the input strings. Let $U'$ denote independent fair bits on $I$, let $Z$ denote a uniform odd-parity vector on $I$, and let an overline denote bitwise complement. Table~\ref{tab:four-pass} follows one target key, with one bit vector per trial. Between the second and third passes the two sides encode complementary bits. We can then change the parity law while preserving the score probability.

\begin{table}[t]
\centering
\small
\begin{tabular}{@{}lll@{}}
\toprule
Stage & Selected side $c$ & Opposite side $1-c$ \\
\midrule
Start (real key) & uniform pair & uniform pair \\
After Pass 1 & encode $U'$ & uniform pair \\
After Pass 2 & encode $U'$ & encode $\overline{U'}$ \\
Middle identity (exact) & encode $Z$ & encode $\overline{Z}$ \\
After Pass 3 & encode $Z$ & uniform pair \\
After Pass 4 (programmed key) & encode $Z$ & encode $Z$ \\
\bottomrule
\end{tabular}
\caption{Four-pass deferred-choice programming schedule for one target key containing source $a$.}
\label{tab:four-pass}
\end{table}

Each pass modifies one potential slot at a time in a fixed public order over all $\Gamma$ slots, doing nothing if a slot is unused by the target key. At an intermediate step all encoded sides, before and after the cut, use entries of a single full vector drawn under the rule for that pass. An unused slot or missing target query produces identical score probabilities at the two endpoints.

\begin{itemize}
\item \emph{Pass~1:} Since $a' + q U'_j$ is uniform modulo $2q$ for fair $U'_j$, the intercept $b_c$ in~\eqref{eq:paired-encode} is uniform modulo $2q$ even given the entire hidden state and $v_c$. The reduction can therefore use the first $m$ challenge columns as $L_c$ at setup and their response as $v_c$ at the target query, drawing $b_c$ uniformly. It knows $(r_c, h_c)$ and can compute all other uses of $L_c$ locally. The noisy and uniform LWE laws give the two endpoints exactly.
\item \emph{Passes~2, 3, and~4 (changing the opposite side $1-c$):} The reduction needs one more LWE column on this side. For this slot alone we replace $u_{1-c} = L_{1-c} r_{1-c}$ by an independent uniform vector from setup onwards, including in all earlier queries. Since $r_{1-c}$ is used nowhere else, equation~\eqref{eq:lhl} charges $\delta$ at each endpoint, or $2\delta$ per slot per pass. The first $m+1$ challenge columns can now serve as $[L_{1-c} \mid u_{1-c}]$. The reduction knows its fair choice $c$ even at slots never disclosed. At the target encoding it uses the first $m$ response entries as $v_{1-c}$ and the $(m+1)$-st in place of $s u_{1-c} + e'$ in~\eqref{eq:paired-encode}. It samples all other uses of $[L_{1-c} \mid u_{1-c}]$ locally. On a uniform LWE row, doubling the uniform $(m+1)$-st scalar and adding the fair bit $d'$ makes $b_{1-c}$ uniform modulo $2q$ even for a prescribed bit correlated with other slots. This proves the computational step in both directions across Passes~2, 3, and~4. In Pass~2, fresh fair bits on side~$c$ suffice at slots whose opposite side is still uniform. Once encoded, the opposite side must use the complement of the very same trial bit.
\end{itemize}

\subsection{The middle identity}\label{sec:middle-identity}

At the center of Table~\ref{tab:four-pass}, let $Z'$ be the vector of selector bits across trials under either rule ($U'$ or $Z$). At a used slot $(j, y_j, \tau)$ the selected side $c_{j,\tau}$ encodes $Z'_{j,\tau}$ and the opposite side encodes its complement. In the fixed order of sides $0$ and $1$, the first bit is $o_{j,\tau} = Z'_{j,\tau} \oplus c_{j,\tau}$ and the second is $o_{j,\tau} \oplus 1$. The orientation vector is thus $o = Z' \oplus c$. We fix both sides $(L_l, r_l, h_l)$ of every hidden state, leaving the choices $c$ free. Earlier programmed keys encode the same bit on both sides, and later real keys never consult the hidden state.

\begin{itemize}
\item \emph{Pre-challenge target key:} Conditional on the fixed query and hidden state (without $c$), the vector $o = Z' \oplus c$ is independent uniform under both rules because $c$ is uniform and independent of $Z'$. We may therefore sample $o$ first and defer $c = o \oplus Z'$ at the target key's slots. The entire transcript up to submission of the challenge pair depends only on $o$, with no access to the deferred choices $c$. On every scored legal branch, the target key rejects the challenge word, so in \emph{every} trial at least one coordinate $j \in I$ satisfies $y_j \ne x_j$, leaving only a strict subset of the target key's slots disclosed in the ciphertext. For this now-fixed strict subset, the restriction of $Z'$ is uniform under both $U'$ and $Z$. Hence the disclosed choices $c = o \oplus Z'$ have identical joint distributions with $o$, all other challenge slots use independent choices, and the entire post-challenge continuation has identical law. Missing, irrelevant, or illegal challenges contribute zero to both scores.
\item \emph{Post-challenge target key:} Here the pre-query history, both sides of every hidden state and the choices $c$ disclosed in the challenge ciphertext are already fixed. All undisclosed choices remain independent fair bits. For a legal relevant target key, rejection ensures that the disclosed slots form a strict subset in each trial, on which the fresh $Z'$ is jointly uniform under both $U'$ and $Z$; the undisclosed choices independently pad the remaining entries of $o = Z' \oplus c$ to uniform even given the disclosed entries. Thus the full vector $o$ is identically uniform under both rules.
\end{itemize}

The proper subset in each trial is what makes the score probabilities equal across the middle row of Table~\ref{tab:four-pass}. Neither case requires a guess of the challenge word or the accepting set. The argument would fail for a common acceptance, where the entire set of slots is disclosed. Across at most $Q$ key queries (where $Q$ is any polynomial bound on the specific client's request count, such as its running time, used only in the proof), programming all keys containing source $a$ in one direction uses at most $4Q\Gamma$ signed decision-LWE comparisons and statistical distance at most $6Q\Gamma\delta$.

\section{Removing One Source After Programming}\label{sec:source-removal}

Once the keys using source $a \in \{0,\ldots,d\}$ have been programmed, their sharing matrices have the rank needed to simulate that source without its trapdoor. Some other sources may already have been removed. \emph{Removing} a source $i$ means replacing $c_i$ and $f_i$ (or $c_*$ when $i = 0$) in~\eqref{eq:ciphertext} by independent uniform rows, and replacing \emph{every} ordered-pair block $C_{r,s,\nu}$ having $r = i$ or $s = i$ by an independent uniform row. Input strings $t_j$ are always transmitted unchanged, and an already-removed block stays uniform (once per block). All public matrices remain present.

The reduction embeds one plain decision-LWE instance $([A \mid U'], (v, v_*))$ from Section~\ref{sec:params} at $A_a = A$, with $U = U'$ if $a = 0$. It generates all other sources honestly with their real trapdoors $P_i$ ($i \ne a$) and samples the complete hidden state of Section~\ref{sec:programming}. We write $t_{j,b}$ for the input string at position $j$ and value $b$, suppressing trial indices. Before any key queries, the reduction programs all public blocks belonging to source $a$ by drawing an independent uniform binary matrix $R_\bullet$ with $m$ rows for each block and setting
\begin{equation}\label{eq:embed}
\begin{aligned}
 D_{ajb,\nu} &= A R^D_{ajb,\nu} + t_{j,b,\nu} G && \text{for every } j, b,\\
 B_{iab,\nu} &= A R^B_{iab,\nu} && \text{for every } i \ne a \text{ and every } b,\\
 F_{a,b} &= A R^F_{a,b} && \text{if } a > 0.
\end{aligned}
\end{equation}
Here $a$ is the \emph{first} index of every programmed $D$-block and the \emph{second} index of every programmed $B$-block. The reduction samples the remaining public blocks independently and uniformly and keeps all matrices $R_\bullet$ private. At the challenge it sets $c_a = v$. For each surviving bracket $[\cdot]_a$ in~\eqref{eq:ciphertext} whose index matches $x_j$ at the corresponding position, it substitutes $v R_\bullet$ using the private matrix from~\eqref{eq:embed}. If $a = 0$, it sets $c_* = v_* + \Delta(0^{\lambda_{\mathrm{val}}}, m_{\rmin})$. The other sources suffice to compute all remaining terms locally. The input strings at removed positions stay unchanged.

\subsection{The target equations}\label{sec:target-eqs}

For a key omitting $a$, the reduction knows every trapdoor it needs. For $a \in I$, it generates the programmed masks of Section~\ref{sec:programming} and evaluates each trial on the complete hidden strings $t_{j, y_j}$ for all $j \in I$, even when $y_j \ne x_j$. By Section~\ref{sec:programming}, in each trial the resulting sharing matrix $M$ has full column rank modulo~$3$.

For now we fix arbitrary share matrices $W_{i,b}$ ($i \in I$). We split each path matrix $E_{ij}$ of~\eqref{eq:path-identity} at layer $\nu$ into its top $g$-row block $E^1_{ij,\nu}$ and (when $i \ne j$) its bottom $g$-row block $E^2_{ij,\nu}$ (on the diagonal $i = j$ only $E^1_{jj,\nu}$ exists). Define the integer shift matrix
\begin{equation}\label{eq:shift}
\begin{aligned}
 L_{a,j}^{\rmsh} ={}&
  \sum_{\nu=1}^{\ell} R^D_{aj,y_j,\nu} E^1_{aj,\nu}\\
 &+ [a = j]\sum_{i \in I \setminus \{a\}} \sum_{\nu=1}^{\ell}
   \bigl(R^B_{ia,y_a,\nu} E^1_{ia,\nu}
         + R^D_{aa,y_a,\nu} E^2_{ia,\nu}\bigr)\\
 &+ [a > 0][j = 0] R^F_{a,y_a},
\end{aligned}
\end{equation}
omitting terms whose indicator vanishes. Substituting~\eqref{eq:two-source-block}, \eqref{eq:path-identity}, \eqref{eq:key-target}, and~\eqref{eq:embed} yields the exact algebraic identity
\begin{equation}\label{eq:target-expansion}
 P_{a,j}^{\rmtar}
 = \sum_{b=1}^{2k} M_{bj} W_{a,b} + [a = 0][j = 0] U + A L_{a,j}^{\rmsh}.
\end{equation}
Indeed, for the primary block $Y_{aj}^{[a]}$, the zero upper-right block of $\calD_{aj,y_j,\nu}$ leaves only $H_{aj} + A \sum_\nu R^D_{aj,y_j,\nu} E^1_{aj,\nu}$. For every incoming off-diagonal pair $(i,a)$ ($i \ne a$), the lower terminal block of $\calH_{ia}$ is zero, and the lower row of~\eqref{eq:two-source-block} contributes $A(R^B_{ia,y_a,\nu} E^1_{ia,\nu} + R^D_{aa,y_a,\nu} E^2_{ia,\nu})$ at layer $\nu$; reusing the diagonal block $D_{aa,y_a,\nu}$ adds its path matrices, which is precisely the second line of~\eqref{eq:shift}. By~\eqref{eq:path-identity}, every entry of $L_{a,j}^{\rmsh}$ is nonnegative and bounded by $2kg\ell + 1 \le W_0$. These identities hold for arbitrary $W$, with no assumption that paths are independent of $W$.

\subsection{Sampling a whole trial}\label{sec:whole-trial}

The shift depends on the very shares that the linear system determines. We therefore accept or reject all the preimages for source $a$ together. For sources $i \in I \setminus \{a\}$ we draw $W_{i,b}$ uniformly and hold them fixed throughout the trial. We concatenate the $k$ target blocks horizontally in the column order of $M$. Write $\widetilde{U} \in R^{n \times kV}$ for the concatenation of the constant terms $[a=0][j=0]U$, and $W_a \in R^{n \times 2kV}$ for the concatenation of the $2k$ share matrices of source $a$. Holding the trial's masks fixed, repeat up to $\lambda$ times:
\begin{enumerate}
\item Draw $Z = (Z_j)_{j \in I} \in O^{m \times kV}$ uniformly. Sample $W_a$ uniformly among all solutions to
\begin{equation}\label{eq:linear-solve}
 W_a (M \otimes I_V) = A Z - \widetilde{U},
\end{equation}
where each scalar entry $M_{bj}$ multiplies the corresponding $V$-column block. Because $M$ has full column rank $k$ over $\Fthree$, its rows span $\Fthree^k$ (otherwise elimination leaves a free variable in the right kernel), so $M$ admits a $k \times k$ minor nonsingular modulo~$3$. Performing Gaussian elimination on those $k$ rows over $R = \Zring/3^{64h}\Zring$ using the pivot schedule modulo~$3$ keeps every pivot coprime to~$3$, hence invertible by the integer Euclidean algorithm (since reducing each step modulo~$3$ reproduces the field elimination). Choosing the remaining $k$ row-blocks of $W_a$ independently and uniformly yields a uniform solution, with exactly $q^{nkV}$ solutions for every right-hand side.
\item Compute the integer shifts $L_{a,j}^{\rmsh}$ of~\eqref{eq:shift} using the resulting $W_a$ (and the fixed $W_{i,\bullet}$ for $i \ne a$), and set $K_{a,j} = Z_j + L_{a,j}^{\rmsh}$ over $\Zring$. Accept the \emph{whole} trial if every entry of every $K_{a,j}$ lies in $L = [W_0, S-1-W_0]$. Upon exhausting all $\lambda$ attempts, abort and score zero.
\end{enumerate}
After acceptance, use the genuine trapdoors $P_i$ ($i \ne a$) to sample the responses $K_{i,j}$ of every other source using this same final accepted choice of $W_a$ (whose values can influence lower-block targets at $j \ne a$ via $Y_{aj}^{[j]}$). By~\eqref{eq:target-expansion} and~\eqref{eq:linear-solve}, all simulated key equations $A_a K_{a,j} = P_{a,j}^{\rmtar}$ hold identically.

\begin{lemma}[Whole-Trial Simulation Accuracy]\label{lem:whole-trial}
Conditional on a regular matrix $A$ and all prior histories and private data, the joint distribution of $(W_a, (K_{a,j})_{j \in I})$ produced by the $\lambda$-attempt sampler above has total variation distance at most
\begin{equation}\label{eq:trial-tv}
 (8kV + 1)\delta
\end{equation}
from the reference trial that samples $W_a$ uniformly and draws independent uniform inner preimages $K_{a,j} \in L^{m \times V}$ of the resulting targets $P_{a,j}^{\rmtar}$.
\end{lemma}

\begin{proof}
The count is simplest in reverse, starting from an accepted pair. For any fixed $W_a$ and any tuple of inner solutions $K_a = (K_{a,j})_{j \in I} \in L^{m \times kV}$ satisfying $A K_{a,j} = P_{a,j}^{\rmtar}$, there is \emph{exactly one} outer start producing $(W_a, K_a)$, namely $Z = K_a - L_a^{\rmsh}(W_a)$: every entry of $L_a^{\rmsh}(W_a)$ lies in $[0, W_0]$, so $Z \in O^{m \times kV}$, and~\eqref{eq:target-expansion} implies~\eqref{eq:linear-solve}. Conversely, every accepted pair $(W_a, K_a)$ arises in this way. Each accepted pair therefore has identical unconditional probability $S^{-mkV} q^{-nkV}$ in a single attempt.

Because $A$ is regular, each column of $P_{a,j}^{\rmtar}$ has between $|L|^m q^{-n}(1-\delta)$ and $|L|^m q^{-n}(1+\delta)$ inner preimages in $L^m$. Hence for each fixed $W_a$, the number of accepted inner tuples $K_a$ lies in
\[
 |L|^{mkV} q^{-nkV} (1 \pm \delta)^{kV}.
\]
The single-attempt acceptance probability is therefore at least
\[
 (1 - 2W_0/S)^{mkV} (1-\delta)^{kV} \ge (1 - 2/z^5)(1 - kV\delta) > 1/2.
\]
Conditional on acceptance and on $W_a$, all inner solutions $K_a$ have equal probability, so the conditional law of $K_a$ given $W_a$ matches the reference uniform product fiber exactly. Put $b = kV\delta < 1/8$. Bounding $(1+\delta)^{kV} \le \sum_{r \ge 0} b^r \le 1 + 2b$ and $(1-\delta)^{kV} \ge 1 - b$, the ratio between the maximum and minimum accepted counts over $W_a$ is at most $(1+2b)/(1-b) \le 1 + 8b$. Comparing each $W_a$'s accepted count to the average count bounds the $\TV$ distance of the accepted marginal of $W_a$ from uniform by $8b = 8kV\delta$. The first successful attempt has the same conditional distribution, and exhausting all $\lambda$ attempts occurs with probability at most $2^{-\lambda} = \delta$. Summing gives~\eqref{eq:trial-tv}.
\end{proof}

In Lemma~\ref{lem:whole-trial} the shift $L_a^{\rmsh}$ is determined once $W_a$ is fixed, even if a different choice of shares would change the paths. The count uses one diagonal preimage for the sum in~\eqref{eq:key-target}. It gives no such law for separately sampled preimages of the individual lower-block terms.

\subsection{Comparing the two ciphertext laws}\label{sec:two-laws}

We must compare the two laws before learning which columns the client will use. Write $k_{\max} = d + 1$ and $H_0 = 8z^5$. The latter bounds the total number of binary columns across all $R_\bullet$ in~\eqref{eq:embed}, even counting all possible values $b$ and trials, because there are at most $2(d+1)J\ell g$ columns of each of the two block types ($D$ and $B$) and at most $2V$ columns in $R^F$.

For both laws of the LWE challenge $([A \mid U'], (v, v_*))$, we first replace simulated trials by reference trials. A uniform $A$ fails to be regular with probability at most $\delta$, charged once. On regular matrices Lemma~\ref{lem:whole-trial} costs at most $QJ(8k_{\max}V + 1)\delta$ across all trials. We define reference sampling arbitrarily on empty fibers. Key generation now depends on $R_\bullet$ only through the public blocks~\eqref{eq:embed}, as it already did for keys omitting $a$.

\begin{itemize}
\item \emph{Noisy LWE input:} Here $v = s_a A + e_a$, so $v R_\bullet = s_a A R_\bullet + e_a R_\bullet$. Applying the third counting estimate of Section~\ref{sec:counting} to all binary columns of $R_\bullet$ simultaneously replaces all $(A R_\bullet, e_a R_\bullet)$ by independent uniform public products and $e_a$ times fresh independent binary matrices, while retaining $(A, s_a, e_a)$ and all other independent data, at total $\TV$ cost at most $H_0 \delta$. (The estimate applies to unrestricted uniform $A$, irregularity having already been charged in the previous step.) Adding back the shifts $t_{j,b,\nu} G$ of~\eqref{eq:embed} leaves all public matrices independently uniform and produces the exact joint ciphertext law~\eqref{eq:ciphertext} for source $a$, including all error correlations through $e_a$; when $a = 0$, the extra samples already equal $s_0 U + e_*$.
\item \emph{Uniform LWE input:} Applying the stacked counting estimate of Section~\ref{sec:counting} to $(A R_\bullet, v R_\bullet)$ across all binary columns (retaining $A, v$) replaces every public product and every private product $v R_\bullet$ by independent uniform values at total $\TV$ cost at most $H_0 \delta$. Each surviving ordered-pair ciphertext block incident on source $a$ receives its own independent uniform summand (masking the other source's contribution), the diagonal block is sent only once, $c_a = v$ is independent uniform, $f_a$ (for $a > 0$) becomes independent uniform, and $c_* = v_* + \Delta(0^{\lambda_{\mathrm{val}}}, m_{\rmin})$ (for $a = 0$) becomes independent uniform. This yields precisely the ciphertext law after removing source~$a$.
\end{itemize}

On each side, replace the uniform marginal $A$ by the trapdoor distribution~\eqref{eq:trapdoor} at cost $\delta$ by~\eqref{eq:lhl}, and pay a further $\delta$ for irregularity on a common uniform value in the coupling. For every common regular matrix and resulting trapdoor, Section~\ref{sec:sampler} replaces the reference inner fibers by the actual capped preimage sampler at total cost at most $Q J k_{\max} V \delta$. Both hashing estimates apply to the full collection of potential columns \emph{before} any adaptive word, column selection, or query transcript is chosen. Each endpoint therefore incurs statistical cost at most
\begin{equation}\label{eq:source-error}
 e_{\rmsrc} = \bigl(3 + H_0 + QJ(9k_{\max}V + 1)\bigr)\delta.
\end{equation}
The reference comparison is necessary on \emph{both} endpoints because an exposed hidden string could otherwise remain correlated with the simulated preimages.

\section{Complete Adaptive Reduction and Size Accounting}\label{sec:full-reduction}

For each challenge bit $b_{\mathrm{ch}} \in \{0,1\}$ in turn, we remove the positive indices $a \in \{1,\ldots,d\}$ in increasing order \emph{only where the two challenge words differ} ($x^0_a \ne x^1_a$), and finally remove source~$0$ \emph{only if the two challenge messages differ} ($m^0 \ne m^1$). The hybrids follow prefixes of the public order $(1, 2, \ldots, d, 0)$. Only the challenge determines the removal set. At step $a$, adjacent hybrids agree through the last query whenever removal is unnecessary. We thus compare unconditional scores multiplied by the indicator that step $a$ is needed.

\paragraph{Admissibility and common-accepting keys.}
If $a > 0$ and $x^0_a \ne x^1_a$, then no label $y$ with $y_a \ne *$ can accept both $x^0$ and $x^1$. Consequently, on every legal history, every key specifying $a$ must reject both $x^0$ and $x^1$. Similarly, if $m^0 \ne m^1$, legality forces every key (all of which contain $0 \in I$) to reject both challenge inputs. This verifies the rejection precondition of Section~\ref{sec:programming} for both pre- and post-challenge queries. Any common-accepting key can specify only positions where $x^0_j = x^1_j$ (and can occur only when $m^0 = m^1$), so its active index set $I$ is disjoint from the entire removal set; every such key is answered throughout the hybrid chain using untouched real trapdoors. Moreover, removing differing sources separately on each challenge side never requires any rejecting key to reject an intermediate hybrid word formed by combining parts of $x^0$ and $x^1$.

\paragraph{Closing the chain and explicit reduction.}
At each step $a$ in the order $(1,\ldots,d,0)$, Section~\ref{sec:programming} lets us program all keys containing $a$. After removing the source by Section~\ref{sec:source-removal}, we run Section~\ref{sec:programming} in reverse under the new ciphertext rule. Pre-challenge responses never depend on the eventual removal subset, and zero-scoring on irrelevant branches is computed directly inside each distinguishing test. The chains for $b_{\mathrm{ch}} = 0$ and $b_{\mathrm{ch}} = 1$ end in \emph{identical} joint views. Each surviving positive source has $x^0_j = x^1_j$, so no surviving ordered pair uses a differing bit. Removed positions carry independent real strings with the same unlabelled law. Either $m^0 = m^1$ or $c_*$ is uniform. All legality checks and subsequent key laws coincide.

To combine the two chains into a single distinguishing test, write
\[
 P = 2(d+1), \qquad M_* = \up\bigl(P(8Q\Gamma + 1)\bigr), \qquad C_* = (Q + 1) z^{14}.
\]
Each of the $P$ steps uses at most $4Q\Gamma$ comparisons in each direction and at most one for source removal, giving at most $P(8Q\Gamma + 1)$ signed LWE comparisons. Both worlds score the event $b'=1$. Their common endpoint cancels when we telescope forward for $b_{\mathrm{ch}} = 0$ and backward for $b_{\mathrm{ch}} = 1$. For a uniform-minus-noisy difference we complement the test's \emph{entire} binary output, including zeros on abort. Every term is then a noisy-minus-uniform gap. A single uniform polynomial-time distinguisher $\mathcal{D}$ selects one of the $M_*$ padded indices with fair bits and returns zero on padding. It runs the client at most once and needs neither a sign estimate nor a guess of the challenge bit.

\paragraph{Range-cap budget and final advantage bound.}
We count nonbinary range draws in a real experiment or any implemented distinguishing test. Setup of $A_{i,0}$ uses at most $(d+1)n m_0$ draws. Independent public blocks and $(F, U)$ use at most $n(4H + (2d+1)V)$ draws. The hidden state uses at most $2\Gamma(nm + n + 1)$ draws. Challenge randomness, including removed rows and offsets but skipping redundant terms of removed rows, uses at most $(d+1)(n + m + V + J) + H$ draws. Each key request uses at most $2\Gamma(m + n + 3)$ draws for masks plus at most $2J\lambda k_{\max}^2 n V$ draws for the $W$ matrices (including retries). All remaining box starts, errors, fair bits, and choices use direct binary coins, and the hypothetical reference fibers are never executed. The inequalities after~\eqref{eq:params} imply that every run uses at most $C_*$ nonbinary draws. Combining the programming error $12Q\Gamma\delta$ per step (both directions), the two endpoint costs~\eqref{eq:source-error} per step, and the capped-draw error $\delta^2$ per draw across both real games and both input laws of every implemented test gives
\begin{equation}\label{eq:adv-total}
 \Adv_{\mathrm{HVE}}
 \le M_* \Adv_{\mathrm{LWE}}(\mathcal{D})
    + P(12Q\Gamma\delta + 2e_{\rmsrc})
    + 2(M_* + 1) C_* \delta^2.
\end{equation}
Since $\delta = 2^{-\lambda}$ decays exponentially in $\lambda = 4nw$ while $M_*, P, Q, \Gamma, H_0, C_*$ are polynomial in $(n, d, t, Q)$, every non-assumption term is negligible (for any constant $c$, the ratio of consecutive terms of $n^c 2^{-n}$ tends to $1/2$). No statistical tail conceals an inverse-polynomial error per key.

\paragraph{Bit lengths and runtime.}
Let $D_s = d + 1$, let $L_s = (2d+1)(2D_s - 1)J\ell g$ count the columns of all public ordered-pair blocks, and let $b_K = \lceil \log(4S+1) \rceil$. Encoding each pattern symbol in two bits and each short entry by an offset in $b_K$ bits, the bit lengths of the four scheme objects (with public bounds implicit) are
\begin{equation}\label{eq:sizes}
\begin{array}{ll}
 \mathrm{PK}: & wn\bigl(D_s m + L_s + (2d+1)V\bigr),\\
 \mathrm{MSK}: & D_s m_0 g \quad \text{(with public-key access)},\\
 \mathrm{CT}: & D_s J \ell + w(D_s m + H + D_s V),\\
 \mathrm{SK}_y: & 2d + J\bigl[2k(mw + w + 1) + 2k^2 n V w + k^2 m V b_K\bigr].
\end{array}
\end{equation}
Indeed, there are $2d+1$ value-labelled position slots, each having $D_s$ primary blocks $D_{ijb,\nu}$ and $D_s - 1$ secondary blocks $B_{ijb,\nu}$. Each mask pair $(v_l, b_l)$ occupies $mw + w + 1$ bits. Per trial there are $k^2$ root evaluations, each with at most $(4q+1)(\ell+1)$ states and polynomial-size digit steps. All linear-algebraic steps run in polynomial time, including unit-pivot elimination over $R = \Zring/3^{64h}\Zring$ (the Euclidean remainder algorithm for inverting units terminates in polynomial time because every two nonzero remainder steps at least halve the larger argument, with back-substitution expressing the gcd as an integer combination). None of the four object sizes~\eqref{eq:sizes}, setup work, or input-slot lengths depends on $Q$.

\section{Discrete-Gaussian Plain-LWE Variant}\label{sec:gaussian}

Theorem~\ref{thm:hve-main} also admits a discrete-Gaussian decision-LWE assumption with the modulus $q$ unchanged. The full law assigns probability mass proportional to $\exp(-j^2 / n^2)$ to each $j \in \Zring$ (width $\sqrt{\pi}\,n$ in the $\exp(-\pi j^2/\sigma^2)$ convention, again with polynomial ratio $q/\sigma$). We implement a truncated binary-coin approximation supported in $[-n^2, n^2]$. Write $N' = 2n^2 + 1$ and
\[
 b' = \lambda + \lceil \log N' \rceil + 4, \qquad L' = 8n^2 + b'.
\]
For each $|j| \le n^2$, put $a = j^2/n^2$, compute the exact rational partial sum $\sum_{i=0}^{L'-1} (-a)^i/i!$, and clamp it to $[0, 1]$. Normalize the resulting weights, round all cumulative distribution boundaries down to integer multiples of $2^{-b'}$ (keeping the final boundary equal to~$1$), and sample using $b'$ fair bits. Because the weight at $j = 0$ is $1$, the unnormalized total is at least~$1$, and a common denominator $n^{2L'} L'!$ has polynomial bit length since $L'! \le (L')^{L'}$. A small positive mass can disappear when consecutive cuts round to the same point. The deterministic error estimate needs only containment in the stated interval.

The omitted Gaussian tail $|j| > n^2$ has total probability at most $2 e^{-n^2 - 2}/(1 - e^{-2}) \le 2^{-n^2}$, since consecutive tail terms drop by at least $e^{-2}$ and the normalizer exceeds~$1$ (here $2 < e < 3$ follows by bounding $1/i! \le 2^{1-i}$ for $i \ge 2$, strictly for $i \ge 4$). Repeated integration by parts gives the exact Taylor remainder $(-1)^{L'}\int_0^a e^{-x}(a-x)^{L'-1}/(L'-1)!\,dx$, bounded in magnitude by $a^{L'}/L'!$. Using $(L')^{L'}/L'! \le e^{L'} < 3^{L'}$ bounds the pointwise approximation error by $(3n^2/L')^{L'} \le 2^{-L'}$, and clamping cannot increase it. For nonnegative unnormalized vectors with totals at least~$1$, the $\TV$ distance after normalization is at most the initial $\ell_1$ error (inserting the first vector divided by the second total and applying the triangle inequality). Rounding cumulative boundaries changes the distribution by at most $N' 2^{-b'}$ by coupling on a uniform grid point. Hence each implemented error coordinate is within $2^{-n^2} + \delta$ in $\TV$ of the full discrete Gaussian.

The implemented law preserves independence and the bound $|e|\le n^2$, so the rounding analysis is unchanged. To use the full discrete-Gaussian assumption, couple the $m+V$ errors in its noisy row to the implemented ones. The uniform row needs no coupling. The additional term on the right of~\eqref{eq:adv-total} is therefore at most $M_*(m+V)(2^{-n^2}+\delta)$. The centered-binomial law of Section~\ref{sec:params} incurs no such term.

\par\bigskip\goodbreak
\noindent\textbf{\large Part II: Switching Obstructions for Inner-Product Encryption}
\vspace{-0.4em}

\section{Attribute-Hiding Specification and Related Privacy Notions}\label{sec:obs-spec}

The wildcard in the opening example identifies a source that the key never touches. A zero inner product may instead arise by cancellation among several nonzero terms. We ask what replaces the coordinate argument within the aligned full-column-rank switching architecture for zero-test inner-product encryption (IPE). In the attribute-hiding game of Section~\ref{sec:hve-statement}, each key returns the payload on acceptance and $\bot$ on rejection. Fix a payload $m^0 = m^1$. For $x, y \in \Ftwo^d$ (or more generally $\Fp^d$), let $P_y(x) = [x \cdot y = 0]$. For the challenge attribute pair $(0, x)$ with $x \ne 0$, every legal key accepts \emph{both} $0$ and $x$ (i.e., $y \in x^\perp$), while the labels on which the two endpoints differ are precisely those with $x \cdot y \ne 0$. Every key query in our lower bounds can be issued \emph{after} submitting $(0, x)$, so a reduction cannot inspect pre-challenge queries to learn the subspace $x^\perp$ of future acceptances. The vector $0$ is a genuine attribute. If zero attributes are excluded, embedding $(1, 0)$ and $(1, x)$ with labels $(0, y)$ in dimension $d+1$ yields the identical relation.

The following two specifications impose different requirements. Neither enters the switching lower bounds.
\begin{itemize}
\item \emph{Numeric inner-product decryption:} If decryption outputs the exact inner product $x \cdot y \in \Fp$ while admissibility checks only the zero-test predicate $P_y(x)$, take $p > 2$, $y = e_1$, and $(x^0, x^1) = (e_1, 2e_1)$. Both zero-tests reject, yet the required numeric outputs ($1$ versus $2$) differ; if correctness error on each is at most $\epsilon$, outputting the indicator of answer~$1$ achieves advantage at least $1 - 2\epsilon$.
\item \emph{Key privacy between inequivalent predicates:} If a key must hide the choice between two \emph{inequivalent} predicates $P_0, P_1$ against its holder in the public-key setting, choose any input $x$ on which $P_0(x) \ne P_1(x)$, publicly encrypt $x$, and decrypt with the key; subtracting the two correctness inequalities yields advantage at least $1 - 2\epsilon$ (attained for $0 \le \epsilon \le 1/2$ by flipping a binary output with probability $\epsilon$), even if the challenge ciphertext is restricted to inputs where $P_0$ and $P_1$ agree. Public function privacy restricted to predicates agreeing on every publicly encryptable input would be a different notion.
\end{itemize}

\section{The Aligned \texorpdfstring{F\kern.05em u}{Fu}ll-Rank Switching Interface}\label{sec:switching-interface}

In the switching architecture of Part~I, an honest successful trial on the active columns of a sharing matrix $M$ admits a short reconstruction witness $v$ satisfying
\begin{equation}\label{eq:obs-witness}
 M v = 0, \qquad \beta^{\mathsf{T}} v = 1
\end{equation}
(where $\beta = e_0$ in Part~I). By contrast, simulating an unknown LWE source chooses short starts $Z$ and solves for random shares $W$ in the linear system
\begin{equation}\label{eq:obs-solve}
 W M = A Z - T.
\end{equation}
Block gadgets simply multiply the column dimension. Requiring $M$ to have full column rank modulo a prime divisor $l$ of $q$ makes the map $W \mapsto W M$ surjective over a prime-power ring $R = \Zring/l^e \Zring$, enabling the same uniform sampling rule for every right-hand side $AZ - T$.

Suppose the same columns admit~\eqref{eq:obs-witness}. For every prime divisor $l$ of $q$, the normalization $\beta^{\mathsf T}v=1$ gives some $j$ with $v_j\not\equiv0\pmod l$. Each row in the image of $W\mapsto WM$ annihilates $v$ modulo $l$, but the single row $e_j^{\mathsf T}$ has product $v_j$. Thus~\eqref{eq:obs-solve} cannot be solved for \emph{every} right-hand side. Consistent right-hand sides are counted below. Conversely, over $\Zring/l^e\Zring$, full column rank modulo $l$ gives a square row minor of unit determinant. After choosing the excess entries of each row of $W$ freely, this minor determines the remaining entries uniquely.

Let $E$ be the event that the visible read admits~\eqref{eq:obs-witness} for its specified matrix and columns. If $\Pr(E)\ge1-\epsilon$ and the modified read law is within $\delta$ in $\TV$, then $\Pr_{\mathrm{mod}}(E)\ge1-\epsilon-\delta$. For that same matrix and those same columns, full rank has probability at most $\epsilon+\delta$. For a larger matrix the same argument applies if the witness extends by zeros on new columns, the old rows still annihilate it and every added row annihilates it as well. An arbitrary extra row can destroy the witness. For a joint read of several trials take $E$ to mean that at least one trial reconstructs. Then simultaneous full rank of all trials is contained in $E^c$. This argument uses the successful-read event directly. Section~\ref{sec:middle-identity} treats strict subsets disclosed on rejecting keys.

\subsection{Cost of retrying with a rank-deficient matrix}\label{sec:retry-cost}

An exact quantitative version of the conflict rules out skipping the full-rank requirement and simply retrying~\eqref{eq:obs-solve} on inconsistent right-hand sides. Work over $R = \Zring/q\Zring$ for \emph{any} modulus $q \ge 2$. For a matrix $M$ with $k$ columns over $R$, define the row-space subgroup and its index
\[
 \calL = \{w M : w \text{ a row over } R\} \subseteq R^k, \qquad h_M = q^k / |\calL|.
\]
Cosets of $\calL$ partition $R^k$ into $h_M$ equal classes. Fix $A \in R^{n \times m}$ and $T \in R^{n \times k}$. Conditional on all data fixing $(M, A, T)$, suppose the $k$ columns of $Z$ are independent and each column of $AZ$ assigns probability in $q^{-n}[1-\delta, 1+\delta]$ to every vector in $R^n$ (precisely the regular-box condition of Section~\ref{sec:counting}). Then
\begin{equation}\label{eq:retry-prob}
 (1-\delta)^k h_M^{-n}
 \le \Pr[\exists W : W M = A Z - T]
 \le (1+\delta)^k h_M^{-n}.
\end{equation}
Indeed, consistency holds precisely when each of the $n$ rows of $AZ - T$ lies in $\calL$, giving $|\calL|^n$ admissible realizations of $AZ$; multiplying the columnwise probability bounds and summing yields~\eqref{eq:retry-prob} (exact equality $h_M^{-n}$ holds for uniform columns). Replacing $M$ by $M \otimes I_b$ replaces $k$ by $kb$ and $h_M$ by $h_M^b$, since grouping coordinates by their second index yields $b$ independent row maps.

Whenever~\eqref{eq:obs-witness} holds modulo~$q$, the map $w \mapsto wv$ on $R^k$ is surjective onto $R$ (because $\beta^{\mathsf{T}}v = 1$) and vanishes on $\calL$; since its fibers have equal size by translation, $h_M \ge q$ (equality is attained by projecting onto the first $k-1$ coordinates with a witness on coordinate~$k$). If only a right kernel modulo a prime divisor $l \mid q$ is known, the analogous map into $\mathbb{F}_l$ yields $h_M \ge l$. For the signed cyclic matrix~\eqref{eq:cycle-matrix} of Part~I on an unerased even-parity read, the first $k-1$ cyclic rows have a triangular unit minor on the last $k-1$ columns, generating at least $q^{k-1}$ rows, while the witness gives the reverse inequality; hence $h_M = q$ exactly (including for $k = 1$). Even before imposing the inner-box condition, each attempt at~\eqref{eq:linear-solve} therefore succeeds with probability at most $(1+\delta)^{kV} q^{-nV}$ (at most $2q^{-nV}$ whenever $kV\delta \le 1/2$), so $s$ fresh retries succeed with probability at most $2s q^{-nV}$ even if the history selects the next matrix satisfying these conditions. Requiring a single successful read to survive already triggers this upper bound whenever its selection precedes the fresh starts. A sampler that draws $Z$ already correlated with the kernel equations would fall outside this interface.

\subsection{The abstract switching model}\label{sec:switch-model}

Splitting randomness across multiple sources allows a transition to modify only a subset of ciphertext components: keys whose equations depend on those components must use the full-rank alternative~\eqref{eq:obs-solve}, while unaffected keys are answered by untouched trapdoors. We formalize the resulting limits as follows:
\begin{enumerate}
\item \emph{Pre-challenge affected sets.} A switch type $i$ specifies which labels require the full-rank alternative on the relevant read. In the table model this gives a set $B_i$ fixed before the challenge and subsequent requests. In the mark model the corresponding rule is fixed for each label and occurrence as described below. The setup, private state and tapes may be correlated across types.

A \emph{fixed membership table} uses the same bit $1_{B_i}(y)$ at every occurrence of $y$. With \emph{independent marks}, conditional on the preassigned probabilities $h_i(y)$, each occurrence has an independent mark of mean $h_i(y)$. The affectedness condition below uses the corresponding bit. On a prescribed list of $u$ copies of a label with marking probability $1/2$, avoidance has probability $1/2$ for a random table and $2^{-u}$ for fresh marks. For the independent legal draws of Section~\ref{sec:rand-capacity}, both conventions give~\eqref{eq:capacity-def} after conditioning on the table or rule.
\item \emph{Avoidance of common acceptances:} A type $i$ is eligible only if no queried common acceptance is affected. Exceptions are charged explicitly in Section~\ref{sec:adaptive-consequences}. Which switches are invoked, in what order, and which are omitted may depend arbitrarily on $x$ and on the \emph{entire} realized query list.
\item \emph{Counterfactual locality:} A switch cannot alter the answer for an \emph{unaffected} label $y \notin B_i$ in the underlying representation. More generally, it suffices that some diagnostic quantity in $[0,1]$ tracking the acceptance behavior changes by $0$ off $B_i$ and by at most $1$ on $B_i$, matching the endpoint acceptance probabilities up to specified errors. Thus for any hypothetical differing label $y$ with $x \cdot y \ne 0$, the executed switches must collectively cover a change of~$1$ (up to errors), without ever issuing $y$ to the adversary.
\end{enumerate}

In Part~I, type $j>0$ has $B_j=\{y:y_j\ne *\}$. Each changed coordinate avoids all common acceptances. Filling removed coordinates with a fixed default gives a diagnostic that changes only on $B_j$. Symbol masks or submodules $V_i$ tested by projections $L_y$ with $B_i=\{y:L_yV_i\ne0\}$ also fit when they meet \emph{all three} conditions. In particular, the rank condition alone gives no locality guarantee. A direction chosen freely after seeing $x$ falls outside the model.

\paragraph{Counting opportunities.}
Index a tape by opportunity, label and occurrence number. Replaying the same type reuses its tape, including the marks for those occurrences. Resampling eligibility creates a new opportunity. The unqueried analytical label $y^*$ uses its single first-occurrence mark. In the weighted model, $\mu_i$ is the input-independent law of the entire tape before selection. A per-request violation bound $\rho$ is measured under this same law, before selection or conditioning on success. For each opportunity sum these probabilities over the $u$ requests under $\mu_i$, then multiply by $w_i$.

\section{Exact Static Switching Cost via Rectangle Covering}\label{sec:static-cost}

A fixed switch type determines two sets, the challenges for which it avoids every common match and the labels it can affect. Their product is a rectangle in the rejection relation. A cover consists of such rectangles whose union is the relation, with overlaps allowed. Let $N = 2^d$ ($d \ge 1$), and suppose a single pre-challenge dictionary of switch types $\{B_i\}_{i=1}^L$ handles every legal query list for every challenge pair $(0, x)$ ($x \ne 0$) without exceptions. For each switch type $i$, define
\[
 A_i = \{x \in \Ftwo^d \setminus \{0\} : B_i \subseteq \{y \in \Ftwo^d : x \cdot y = 1\}\}.
\]
Then every combinatorial rectangle $A_i \times B_i$ lies inside the binary nonorthogonality relation
\[
 \calR_d = \{(x, y) \in \Ftwo^d \times \Ftwo^d : x \cdot y = 1\}.
\]

The minimum number of monochromatic rectangles needed to cover $\calR_d$ was determined exactly by Angluin, Antonopoulos, Fisman, and George~\cite[Lemma~6]{AAFG22}:

\begin{lemma}[Minimum Rectangle Cover of Binary Nonorthogonality; {\cite[Lemma~6]{AAFG22}}]\label{lem:aafg}
Every cover of $\calR_d = \{(x,y) \in \Ftwo^d \times \Ftwo^d : x \cdot y = 1\}$ by combinatorial rectangles $A_i \times B_i \subseteq \calR_d$ uses at least $2^d - 1$ rectangles, and $2^d - 1$ rectangles suffice.
\end{lemma}

\begin{proof}
We include the short extremal-area argument of~\cite[Lemma~6]{AAFG22} for completeness, as its area bound is also used in Sections~\ref{sec:rand-capacity} and~\ref{sec:adaptive-consequences}. For any nonempty rectangle $A \times B \subseteq \calR_d$, let $r = \dim(\spanop_{\Ftwo}(A))$. Picking any $y_0 \in B$ gives a nonzero linear functional $x \mapsto x \cdot y_0$ equal to~$1$ on all of $A$; adding a vector $x_0 \in A$ pairs the two fibers of this functional inside $\spanop(A)$, so $|A| \le 2^{r-1}$. Conversely, picking $r$ linearly independent vectors in $A$ constrains $y \in B$ to satisfy $r$ linearly independent affine equations $x \cdot y = 1$, leaving $d - r$ free coordinates and hence $|B| \le 2^{d-r}$. Therefore $|A||B| \le 2^{d-1}$. Since each of the $2^d - 1$ nonzero vectors $x$ has exactly $2^{d-1}$ nonorthogonal partners $y$, we have $|\calR_d| = (2^d - 1) 2^{d-1}$, forcing at least $2^d - 1$ rectangles. The $2^d - 1$ singleton-label rectangles $\{x : x \cdot y = 1\} \times \{y\}$ ($y \ne 0$) attain equality.
\end{proof}

For a predicate with no rejecting pair, $L=0$ gives the empty code. To call Part~I, which requires at least one position, append a single constant bit and put a wildcard there in every key. This padding leaves every output unchanged.

\begin{theorem}[Static Switching-to-Rectangle-Cover Bridge and Exact Cost]\label{thm:static-cost}
In the exact static switching model of Section~\ref{sec:switch-model}:
\begin{enumerate}
\item Every exact static switching dictionary $\{B_i\}_{i=1}^L$ for binary zero-test IPE induces a rectangle cover $\{A_i \times B_i\}_{i=1}^L$ of $\calR_d$. Consequently, by Lemma~\ref{lem:aafg} (\cite[Lemma~6]{AAFG22}), at least $2^d - 1$ switch types are necessary, and $2^d - 1$ switch types are sufficient.
\item Conversely, for any predicate family admitting an input $x_*$ accepted by all labels, any cover of its rejection relation by $L$ rectangles $A_i \times B_i$ yields an encoding into $L$ binary HVE coordinates (mapping $x \mapsto ([x \in A_i])_{i=1}^L$ and label $y$ to literal~$0$ at coordinate $i$ when $y \in B_i$ and wildcard $*$ otherwise). Whenever rectangle membership is efficiently evaluable and $L$ is polynomial, instantiating this encoding with the HVE scheme of Part~I preserves the entire full adaptive attribute-hiding game.
\end{enumerate}
\end{theorem}

\begin{proof}
For part~(1), fix any nonzero $x \in \Ftwo^d$. For every switch type $i$ with $x \notin A_i$, there exists at least one label $y^{(i)} \in B_i$ with $x \cdot y^{(i)} = 0$. Querying this common-accepting blocking set $\{y^{(i)} : x \notin A_i\}$ (of size at most $L$) forbids every switch type having $x \notin A_i$. By counterfactual locality, the remaining eligible types (all satisfying $x \in A_i$) must still cover every differing label $y$ with $x \cdot y = 1$; thus $(x, y) \in \bigcup_{i=1}^L (A_i \times B_i)$. Hence $\{A_i \times B_i\}_{i=1}^L$ covers $\calR_d$, so $L \ge 2^d - 1$ by Lemma~\ref{lem:aafg}. Conversely, the $2^d - 1$ singleton rectangles $\{x : x \cdot y = 1\} \times \{y\}$ ($y \ne 0$) realize an exact static dictionary (and, via part~(2), a $(2^d-1)$-coordinate HVE representation).

For part~(2), every rejecting pair $(x, y)$ belongs to some $A_i \times B_i$, so coordinate $i$ carries attribute bit~$1$ while label $y$ requires~$0$, triggering rejection; every accepting pair avoids every $A_i \times B_i$ and therefore matches on every specified coordinate. In particular, at common acceptances no specified coordinate changes, so the HVE reduction of Part~I applies verbatim whenever membership is efficiently computable.
\end{proof}

Binary HVE incurs no such explosion: on the zero-literal subfamily anchored at $x_* = 0^d$, $d$ positions are both necessary and sufficient (each coordinate forms one rectangle, and the $d$ pairs $(e_j, \text{test } y_j = 0)$ cannot share a rectangle because all cross pairs accept). General HVE uses both literal values with one hidden source per bit, plus source~$0$ for the payload. Note that Theorem~\ref{thm:static-cost}(1) is a combinatorial necessity assuming the blocking list can be chosen; Section~\ref{sec:adaptive-consequences} removes any need to know the private dictionary or search for blocking labels.

\section{Randomized Schedules and One-Step Capacity Bounds}\label{sec:rand-capacity}

The blocking list in the static argument depends on the dictionary. To test a private dictionary we instead draw the list independently of it. For any prime $p$, put $N = p^d$. We sample $x \in \Fp^d \setminus \{0\}$ uniformly. Given $x$, we draw $u \ge 1$ independent uniform legal labels $y_1, \ldots, y_u \in x^\perp$ with replacement and one independent uniform \emph{analytical} label $y^* \in \Fp^d \setminus x^\perp$. The analytical label is never queried by the client and is used solely to measure coverage.

Condition first on any shared pre-challenge randomness of a single switch opportunity. Let $h : \Fp^d \to [0,1]$ denote its per-label affectedness probabilities, with $h = 1_B$ in the fixed-table convention (where repeated occurrences of a label share the same realized membership bit) and general $h(y) \in [0,1]$ in the independent per-occurrence mark convention. Define the conditional densities
\[
 a_x = \mathbb{E}_{y \notin x^\perp}[h(y)], \qquad
 b_x = \mathbb{E}_{y \in x^\perp}[h(y)].
\]
Under the $u$ independent random legal draws $y_1, \ldots, y_u \in x^\perp$ and independent $y^* \notin x^\perp$, the exact probability that the switch covers $y^*$ while avoiding all $u$ legal queries is
\begin{equation}\label{eq:capacity-def}
 C_u(h) = \mathbb{E}_{x \ne 0}\bigl[a_x (1 - b_x)^u\bigr].
\end{equation}
For a realized table $B$, condition on $(x,B)$. Each independent legal draw misses $B$ with probability $1-b_x$, even though two draws may coincide. For fresh marks, condition on $(x,h)$ and average each mark over its own independent label. In both cases the analytical label is covered independently with probability $a_x$. This proves~\eqref{eq:capacity-def} for each rule in its respective experiment.

To sample $(x, y_1,\ldots,y_u, y^*)$ in polynomial time, we use the equal sizes of the fibers $\{y : x \cdot y = r\}$. For any $i$ with $x_i \ne 0$, uniform independent choices of the other coordinates in $\Fp$ determine $y_i$ uniquely. A legal label uses $r=0$. For $y^*$ we first draw $r$ uniformly from the nonzero elements of $\Fp$. For uniform nonzero $x$ we allow $k$ independent uniform draws before falling back to a fixed nonzero vector, at cost at most $p^{-dk}$. Capped range draws for general $p$ give arbitrarily small inverse-exponential error. The counting bounds below apply to the exact ideal distribution.

Let $C^*_{p,d,u}$ denote the maximum of~\eqref{eq:capacity-def} over all rules $h:\Fp^d\to[0,1]$. This equals the fixed-table maximum. Indeed, include each label $y$ independently in a table with probability $h(y)$. On a fixed list, each distinct legal label contributes its avoidance factor once, so the product is at least the product over all occurrences. The analytical label is distinct from all legal labels. Averaging gives a deterministic table at least as good as $h$, and every table is itself an admissible rule. The maximum thus exists. Write $f_u=u^u/(u+1)^{u+1}$. The next bounds give the sharp order of $C^*_{p,d,u}$ for each fixed prime.

\begin{proposition}[Exact One-Step Switching Capacity]\label{prop:capacity}
In both the fixed-table model and the independent-mark model, for every prime $p$, dimension $d \ge 1$, and $u \ge 1$,
\begin{equation}\label{eq:capacity-bounds}
 \max\left\{f_u, \frac{p-1}{N-1}\right\}
 \le C^*_{p,d,u}
 \le \min\left\{1,\; f_u + \frac{p}{2\sqrt{N-1}},\; 3f_u + \frac{2p^2}{N-1}\right\}.
\end{equation}
In particular, $C^*_{p,d,u} = (1 + o(1))f_u$ whenever $p$ is fixed and $u = o(\sqrt{N})$, and $C^*_{p,d,u} = \Theta(1/u + 1/N)$ uniformly for fixed $p$. Moreover, for $p = 2$,
\begin{equation}\label{eq:binary-endpoint}
 C^*_{2,d,u} \le \frac{1}{(N-1)\bigl(1 - \exp(-2u/N)\bigr)},
\end{equation}
so the lower bound $1/(N-1)$ is asymptotically sharp also as $u/N \to \infty$.
\end{proposition}

\begin{proof}
\emph{Lower bounds.} Two tables account for the two terms in the lower bound. The first is obtained by including each $y \in \Fp^d$ in $B$ independently with probability $t = 1/(u+1)$. For any realization of $(x, y_1,\ldots,y_u, y^*)$, the analytical label $y^*$ is distinct from every legal label $y_r$ (since $x \cdot y^* \ne 0$ whereas $x \cdot y_r = 0$). If $m \le u$ distinct legal labels occur among $\{y_1,\ldots,y_u\}$, the probability that $y^* \in B$ and $\{y_1,\ldots,y_u\} \cap B = \varnothing$ is $t(1-t)^m \ge t(1-t)^u = f_u$. Averaging shows that some deterministic table $B$ satisfies $C_u(1_B) \ge f_u$. Separately, choosing $B = \{y : x_0 \cdot y \ne 0\}$ for a fixed nonzero $x_0$ gives $a_x = 1$ and $b_x = 0$ on all $p - 1$ nonzero scalar multiples of $x_0$, proving $C^*_{p,d,u} \ge (p-1)/(N-1)$.

\emph{Fourier second-moment estimate.} An upper bound must control how much denser the rule can be outside a random hyperplane than inside it. Let $\mu = N^{-1} \sum_y h(y)$ and $\chi(j) = \exp(2\pi \mathrm{i} j / p)$. Define the Fourier coefficients and discrepancy
\[
 c_z = N^{-1} \sum_{y \in \Fp^d} h(y) \chi(z \cdot y), \qquad
 L_x = b_x - a_x = \frac{p}{p-1} \sum_{j=1}^{p-1} c_{jx}.
\]
The second equality follows from $\frac{1}{p}\sum_{j=0}^{p-1} \chi(j x \cdot y) = [x \cdot y = 0]$, which gives $b_x = \mu + \sum_{j=1}^{p-1} c_{jx}$, combined with $p\mu = b_x + (p-1)a_x$. Expanding $\sum_{z \in \Fp^d} |c_z|^2$, cross terms $y \ne y'$ vanish by the geometric sum over a coordinate where $y_i \ne y'_i$, leaving $\sum_{z \ne 0} |c_z|^2 = N^{-1}\sum_y h(y)^2 - \mu^2 \le \mu(1-\mu)$ (using $h(y) \in [0,1]$). By Cauchy--Schwarz, $|\sum_{j=1}^{p-1} c_{jx}|^2 \le (p-1)\sum_{j=1}^{p-1} |c_{jx}|^2$. Averaging over $x \ne 0$ and noting that $x \mapsto jx$ permutes $\Fp^d \setminus \{0\}$ yields
\begin{equation}\label{eq:fourier-l2}
 \mathbb{E}_{x \ne 0}[L_x^2] \le \frac{p^2 \mu(1-\mu)}{N-1}.
\end{equation}

\emph{Upper bounds in~\eqref{eq:capacity-bounds}.} The function $b(1-b)^u$ has derivative $(1-b)^{u-1}(1 - (u+1)b)$ and therefore achieves its maximum on $[0,1]$ at $b=1/(u+1)$, with value $f_u$. Substituting $a_x \le b_x + |L_x|$ into~\eqref{eq:capacity-def} and applying $\mathbb{E}|L_x| \le \sqrt{\mathbb{E}[L_x^2]}$ together with~\eqref{eq:fourier-l2} and $\mu(1-\mu) \le 1/4$ gives $C_u(h) \le f_u + p/(2\sqrt{N-1})$.

The square root in this estimate loses precision when $u$ is large. For the third bound we retain the second moment and may assume $\mu > 0$ (the case $\mu = 0$ is trivial). We claim that
\[
 a_x \le 3 b_x + 2 L_x^2 / \mu.
\]
When $L_x \ge 0$, $a_x \le b_x$ immediately. When $L_x < 0$, set $t = -L_x / \mu > 0$; substituting $b_x = \mu + (p-1)L_x/p$ and $a_x = \mu - L_x/p$ reduces the claimed inequality to $2 - (3 - 2/p)t + 2t^2 \ge 0$, which holds since $2 - 3t + 2t^2 = 2(t - 3/4)^2 + 7/8 > 0$. Multiplying by $(1 - b_x)^u$, taking expectations, and applying~\eqref{eq:fourier-l2} gives $C_u(h) \le 3f_u + 2p^2/(N-1)$. Note also that $1/(3(u+1)) \le f_u \le 1/(u+1)$ because $(1 + 1/u)^u \le \sum_{j=0}^u 1/j! \le 3$ (as $j! \ge 2^{j-1}$ for $j \ge 1$).

\emph{Sharper binary bound~\eqref{eq:binary-endpoint}.} For $p = 2$ we can return to the rectangle area estimate. A random subset $D \subseteq \Ftwo^d$ includes each $y \in \Ftwo^d$ independently with probability $1 - \exp(-2u h(y)/N)$. For any fixed $x \ne 0$, the event $D \cap x^\perp = \varnothing$ has probability $\prod_{y \in x^\perp} \exp(-2u h(y)/N) = \exp(-u b_x) \ge (1 - b_x)^u$ (as $1 - s \le e^{-s}$ for $s \ge 0$). Independently, by concavity of $s \mapsto 1 - \exp(-2us/N)$ on $[0,1]$, the expected density of $D$ on $\{y : x \cdot y = 1\}$ is at least $(1 - \exp(-2u/N)) a_x$. For every realized subset $D$, the average over $x \ne 0$ of $\frac{|D \cap \{y : x \cdot y = 1\}|}{N/2} \cdot [D \cap x^\perp = \varnothing]$ equals $|A(D)||D| / ((N-1)N/2)$ where $A(D) = \{x \ne 0 : D \subseteq \{y : x \cdot y = 1\}\}$, which is at most $1/(N-1)$ by the area bound $|A(D)||D| \le N/2$ of Lemma~\ref{lem:aafg}. Taking expectations over $D$ yields~\eqref{eq:binary-endpoint}.
\end{proof}

Proposition~\ref{prop:capacity} characterizes the single-step counting resource only and does not imply that an encryption scheme attains every intermediate capacity value.

\section{Consequences for Adaptive Reductions}\label{sec:adaptive-consequences}

The schedule may depend on the entire list $Y=(y_1,\ldots,y_u)$. Under the tape convention of Section~\ref{sec:switch-model}, each label uses successive occurrence numbers, and $y^*$ uses occurrence one. For fixed $(x,Y)$ the usage measure counts the weight assigned to a tape without dividing by the probability of use.

\begin{theorem}[Dictionary and Weighted Switch Cost]\label{thm:cost}
Consider the random experiment $(x, y_1,\ldots,y_u, y^*)$ of Section~\ref{sec:rand-capacity} over $\Fp^d$, and suppose a reduction's switch opportunities follow a pre-challenge law independent of $(x, y_1,\ldots,y_u, y^*)$, while the realized schedule may select any eligible subcollection depending on $x$ and $(y_1,\ldots,y_u)$. Let $1 - \epsilon$ lower-bound the expected required endpoint change of the diagnostic at $y^*$, and let $\gamma$ upper-bound the expected total uncovered change (including failures and avoidance violations).
\begin{enumerate}
\item \emph{Fixed dictionary:} Any dictionary of $L$ switch types satisfies
\begin{equation}\label{eq:dict-cost}
 1 - \epsilon - \gamma \le L \, C^*_{p,d,u}.
\end{equation}
In particular, for $p = 2$,
\[
 L \ge \frac{1 - \epsilon - \gamma}{3/(u+1) + 8/(2^d - 1)}.
\]
\item \emph{Weighted randomized reductions:} More generally, suppose each switch opportunity $i$ has conditional usage measure (given the challenge and query schedule) dominated pointwise on every event, before any success conditioning, by $w_i \ge 0$ times an input-independent probability law $\mu_i$ (including any tapes defining affected sets). Then~\eqref{eq:dict-cost} holds with $L$ replaced by $\sum_i w_i$. If an avoidance violation has pre-selection probability at most $\rho$ per legal request per opportunity, the total avoidance-violation charge is at most $u \rho \sum_i w_i$.
\end{enumerate}
\end{theorem}

\begin{proof}
Let $E_i$ be coverage of $y^*$ together with avoidance of every legal occurrence. By locality, each distinct eligible opportunity used on $E_i$ accounts for at most one unit of the required change beyond the uncovered charge. Replays add nothing. For any tape let $B^{(1)}$ be the labels marked at their first occurrence. On $E_i$, $y^*\in B^{(1)}$ and every distinct legal label lies outside $B^{(1)}$. Conditional on the tape, the first-occurrence event has probability $C_u(1_{B^{(1)}})\le C^*_{p,d,u}$. This gives part~(1), including for occurrence tapes.

For part~(2), integrate the indicator of $E_i$ against the usage measure for each $(x,Y)$ and then average over the independent experiment. Domination and the same first-occurrence bound give
\[
 1-\epsilon-\gamma \le \sum_i w_i\Pr_{\mu_i,x,Y,y^*}(E_i)
                     \le C^*_{p,d,u}\sum_i w_i .
\]
Here the label experiment is independent of each tape under $\mu_i$. No independence across opportunities is needed. Applying domination to the sum of the $u$ violation indicators gives at most $w_i u\rho$ for each $i$ before conditioning on success. Summing proves the claim.
\end{proof}

For fixed prime $p$, $u\ge1$ and $1-\epsilon-\gamma>0$, equations~\eqref{eq:capacity-bounds} and~\eqref{eq:dict-cost} give
\[
 \sum_i w_i=\Omega_p\bigl((1-\epsilon-\gamma)\min\{u,N\}\bigr).
\]
The constants depend on $p$. For example, when $d=1$, marking every nonzero label gives capacity one for every $u$. For a fixed polynomial dictionary of size $L=L(n,d)$, take $p=2$, $d=n$ and $u=\lceil24(L+1)\rceil$. Then $LC^*_{2,n,u}\le1/8+8L/(2^n-1)<1/4$ for large $n$, contradicting negligible $\epsilon+\gamma$. This list requires no knowledge of the dictionary. A guess renormalized by its success probability $s>0$ incurs weight $1/s$.

\paragraph{Tightness of the fractional covering relaxation.}
For fixed prime $p$ and $u\ge1$, the fractional covering cost is $\Theta_p(\min\{u,N\})$ for unit coverage. We weight each subset $B$ by its probability under independent inclusion with $t=1/(u+1)$ divided by $f_u$. Every legal list and differing label receive weight at least $t(1-t)^u/f_u=1$, even with repetitions. The total is $1/f_u\le3(u+1)$. Alternatively, for every prime the $N-1$ singleton-label rectangles $\{x:x\cdot y\ne0\}\times\{y\}$, one for each $y\ne0$, have weight one each. These bounds match the lower bound in order when $1-\epsilon-\gamma$ is bounded away from zero. A fractional cover supplies no cryptographic simulation by itself. The dictionary obstruction uses that its size is fixed independently of $u$.

For each result below, draw fresh uniform $x\ne0$ and conditionally uniform $y^*\notin x^\perp$ as in Section~\ref{sec:rand-capacity}. Measure $\epsilon$ and $\gamma$ in the experiment with the \emph{actual} list required by that result, including the empty basis at $d=1$. An average for independent legal queries need not apply to a prescribed basis or a low-weight list. Each structural condition on inactivity refers to a single realized locus shared across requests.

\begin{theorem}[Simultaneous Subspace Preservation and Linear Inactivity]\label{thm:subspace}
For $p = 2$, suppose each eligible switch opportunity used at $(0, x)$ must leave every label in $x^\perp$ unaffected (even unqueried labels). Then under the domination model of Theorem~\ref{thm:cost}(2),
\begin{equation}\label{eq:exp-weight}
 \sum_i w_i \ge (1 - \epsilon - \gamma)(2^d - 1).
\end{equation}
The same lower bound~\eqref{eq:exp-weight} holds when switches need avoid only the \emph{queried} legal labels, provided the complement $\Ftwo^d \setminus B_i$ of every affected set is an $\Ftwo$-linear subspace and the client issues a $d-1$-element basis of $x^\perp$ after the challenge.
\end{theorem}

\begin{proof}
In the first case, take $x \in \Ftwo^d \setminus \{0\}$ uniform and $y^*$ uniform outside $x^\perp$. For any fixed affected set $B$, the event $B \cap x^\perp = \varnothing$ holds precisely when $x \in A(B) = \{x \ne 0 : B \subseteq \{y : x \cdot y = 1\}\}$. By the area bound $|A(B)||B| \le 2^{d-1}$ of Lemma~\ref{lem:aafg}, a fixed opportunity covers $y^*$ while preserving $x^\perp$ with probability at most $1/(2^d - 1)$. Integrating against each dominating law $w_i \mu_i$ and summing gives~\eqref{eq:exp-weight}.

In the second case, pick a coordinate $k$ with $x_k = 1$ and let the client query the $d-1$ basis vectors $e_j + x_j e_k$ ($j \ne k$) of $x^\perp$ (for $d = 1$ the basis is empty and every subspace already contains~$0$). Any linear subspace $\Ftwo^d \setminus B_i$ containing this basis contains all of $x^\perp$, reducing to the first case.
\end{proof}

For a masked linear encoding with inactivity locus $\{y : L_y V_i = 0\}$ linear in $y$ over $\Ftwo$, the dimension of $V_i$ can be arbitrarily large. Even a pre-challenge guess of a dense direction incurs the exponential cost~\eqref{eq:exp-weight} after $d - 1$ post-challenge queries. The $2^d - 1$ functionals $y \mapsto y \cdot v$ ($v \ne 0$) attain the bound at zero error in the counting model by using $v = x$. Dimension alone would suggest only $d$.

\section{Polynomial Inactivity Loci and Unrelated Moduli}\label{sec:poly-loci}

Theorem~\ref{thm:subspace} extends beyond $\Ftwo$-linear inactivity to arbitrary bounded-degree polynomial equations over unrelated commutative rings (such as the odd ciphertext ring $R = \Zring/q\Zring$). In a unital coefficient ring $R$ the Boolean inputs are $0_R,1_R$. More generally, for integer inputs evaluate each monomial by letting its integer value act on the additive group of its coefficient. This agrees with ordinary evaluation in a unital ring and also covers rings without identity.

\begin{theorem}[Bounded-Degree Polynomial Inactivity over Arbitrary Commutative Rings]\label{thm:poly-loci}
For binary IPE ($p = 2$), suppose the complement $\Ftwo^d \setminus B_i$ of each affected set is the common zero set of arbitrarily many polynomials of total degree at most $r \ge 1$ in the $d$ canonical binary coordinates $y_1, \ldots, y_d \in \{0, 1\}$, where coefficients may be private and may live in arbitrary (possibly different) commutative rings, including $\Zring/q\Zring$ for any modulus $q$. If the post-challenge client queries all legal labels $y \in x^\perp$ of Hamming weight at most $2r$---a list of size at most $\sum_{j=0}^{\min(d, 2r)} \binom{d}{j}$, polynomial in $d$ for every fixed $r$---then~\eqref{eq:exp-weight} holds. For every $r \ge 1$, the exact cost $2^d - 1$ is attainable when $\Ftwo$ coefficients are allowed.
\end{theorem}

\begin{proof}
The interpolation must work even when the coefficient ring has no relation to the binary field. We obtain a Boolean cube inside the hyperplane by grouping disjoint coordinates. Fix any nonzero $x \in \Ftwo^d$ and any $y \in x^\perp$. Since $x \cdot y = 0 \pmod{2}$, the coordinates where $x_j = y_j = 1$ occur in even number and can be partitioned into disjoint pairs; each remaining coordinate where $y_j = 1$ and $x_j = 0$ is kept as a singleton. Let $v_1, \ldots, v_s \in \{0,1\}^d$ be the indicator vectors of these disjoint pairs and singletons, so $y = \sum_{a=1}^s v_a$ with pairwise disjoint supports, every $v_a$ has Hamming weight $1$ or $2$, and every subset sum $\sum_{a \in S} v_a$ lies in $x^\perp$.

For any polynomial $f(y_1, \ldots, y_d)$ of total degree at most $r$ over any commutative ring, substitute $y = \sum_{a=1}^s t_a v_a$ for variables $t_1, \ldots, t_s \in \{0,1\}$. Because the supports of $v_a$ are disjoint, this substitution is exact over $\Zring$ (no carries occur), and replacing every positive power $t_a^e$ ($e \ge 1$) by $t_a$ produces a multilinear polynomial $\tilde{f}(t_1, \ldots, t_s) = \sum_{|S| \le r} c_S \prod_{a \in S} t_a$ of degree at most $r$ agreeing with $f(\sum_a t_a v_a)$ on $\{0,1\}^s$. Every assignment $t \in \{0,1\}^s$ of weight at most $r$ yields a legal label $\sum_a t_a v_a \in x^\perp$ of Hamming weight at most $2r$, on which $f$ vanishes by hypothesis. Inducting on $|S| = 0, 1, \ldots, r$, evaluating $\tilde{f}$ at the indicator of $S$ gives $c_S$ plus coefficients of proper subsets already shown to vanish, forcing $c_S = 0$ for all $|S| \le r$. Hence $f(y) = \tilde{f}(1,\ldots,1) = 0$. Thus every switch avoiding the queried list of weight at most $2r$ leaves all of $x^\perp$ unaffected, and Theorem~\ref{thm:subspace} yields~\eqref{eq:exp-weight}. The linear functionals of Section~\ref{sec:adaptive-consequences} attain $2^d - 1$.
\end{proof}

Two prime-field extensions sharpen the scope:
\begin{itemize}
\item \emph{$\Fp$-linear inactivity for any prime $p$:} If every complement $\Fp^d \setminus B_i$ is an $\Fp$-linear subspace, querying the $d-1$ basis vectors $e_j - (x_j/x_k)e_k$ ($j \ne k$, where $x_k \ne 0$) forces any eligible switch to leave all of $x^\perp$ unaffected. Any proper subspace containing $x^\perp$ equals $x^\perp$ (adding one outside vector yields a basis), and two nonzero linear forms with the same kernel are scalar multiples; hence each nontrivial switch can serve at most $p-1$ challenge vectors, giving exact zero-error cost $(p^d - 1)/(p - 1)$ (attained by one normalized direction per projective line).
\item \emph{Bounded-degree polynomials over unrelated rings for fixed prime $p$:} Let canonical representatives of $\Fp$ lie in $\{0,\ldots,p-1\}$ and let the client query all legal $y \in x^\perp$ of Hamming weight at most $pr$. Given any $y \in x^\perp$, partition its nonzero coordinates into disjoint groups of size at most $p$ whose weighted sums $\sum x_j y_j \equiv 0 \pmod{p}$: as long as more than $p$ nonzero coordinates remain, the first $p + 1$ partial sums (including the empty sum) contain a repetition modulo~$p$, whose intervening nonempty block of size at most $p$ has zero sum and can be peeled off, leaving the remainder still in $x^\perp$. Retaining the actual coordinate values in disjoint vectors $v_a$ and applying the same multilinear Boolean interpolation over $\Zring$ forces vanishing on all of $x^\perp$. The list has size at most $\sum_{j=0}^{\min(d,pr)}\binom dj(p-1)^j$. For a \emph{fixed} affected set $B$, take $h=1_B$ and let $u\to\infty$ in the finite sum~\eqref{eq:capacity-def}. Its limit $\mathbb E_x[a_x1_{\{b_x=0\}}]$ is the probability of covering $y^*$ while missing all of $x^\perp$. By~\eqref{eq:capacity-bounds} this is at most $2p^2/(p^d-1)$ for every $B$. Integrating this uniform bound against each dominating law and summing gives
\[
 \sum_i w_i \ge (1-\epsilon-\gamma)\frac{p^d-1}{2p^2}.
\]
\end{itemize}

The bounds are uniform in the number of component equations, erasure rules and noise budgets. The polynomials must characterize switch \emph{inactivity}. A description of the final inner-product predicate alone does not suffice.

\section{Scope, Boundaries, and Finite Verification}\label{sec:boundary}

The wildcard in $(1,*,0)$ lets us change the middle bit while leaving the key untouched. HVE has this property for every common match. A single shared source would instead force aligned simulation on common acceptances. For zero-test IPE, preserving legal labels incurs the covering costs above under advance choice, avoidance and locality, independently of the computational assumption.

If a direction were freely available \emph{after} seeing $x$, the single step from $0$ to $x$ along $V = \spanop(x)$ would affect exactly $\{y : x \cdot y \ne 0\}$. This violates advance-choice domination and says nothing about how to alter published matrices or previously issued keys under plain LWE. Part~II does not cover samplers that produce consistent rank-deficient right-hand sides on affected common acceptances or computational reductions that dispense with the locality condition of Section~\ref{sec:switch-model}. The unrestricted construction of stateless $Q^0$ full attribute-hiding IPE from polynomial-modulus plain LWE remains open.

\paragraph{Finite verification.}
The companion \texttt{verify.py} checks finite instances with exact integer and rational arithmetic.
\begin{enumerate}
\item At full support we evaluate~\eqref{eq:sizes} and selected size, slack and sampling-budget inequalities for eight parameter triples and both validation widths. Lengths come from formulas, with no independent serialization test. We check centered-binomial variance for $2\le n\le6$ and rational Taylor and cumulative-cut bounds for $n=2,3,4$ at reduced precision ($14$ in place of $\lambda$).
\item We enumerate binary rectangle areas through $d=4$, make $3{,}200$ table and query-count comparisons for $(p,d)=(2,3),(3,2),(5,1)$, and check the basis construction. The $71{,}650$ interpolation identities use binary inputs through $d=6$ and $r=1,2$. General mark probabilities and odd-prime interpolation are treated analytically.
\item The checks cover $5{,}460$ signed cycles with erasures through $k=6$, selected systems modulo~$81$, safe reads at three odd moduli, the two uniformity identities and proper-subset orientation counts. Small examples test $32$ image indices, consistency probabilities, hashing with and without a retained error, inner-box fibers and a toy bijection $(Z,W)\mapsto(K,W)$.
\item Of eight toy columns ($n=1$, $q=243$), six check programmed equations and the shifts in~\eqref{eq:shift}. Two check noisy matching recovery, one of them also counting false-match residues. The $31{,}182$ legal schedules through $d=4$ test one pattern at a time.
\end{enumerate}
These tests neither simulate adaptive transcripts nor establish general security. The analytic bound~\eqref{eq:adv-total} uses the centered-binomial law of Section~\ref{sec:params}. Full discrete-Gaussian decision-LWE adds $M_*(m+V)(2^{-n^2}+\delta)$ to the right-hand side as in Section~\ref{sec:gaussian}.

\section*{Author Contributions and Use of AI}

Qian Peng and Peiwei Wu conceived the research program, shaped the theoretical framework and proof strategy, reviewed and revised the manuscript, and take responsibility for the content of the paper. AI tools (Antigravity and Codex) assisted with proof exploration, verification scripting, and manuscript preparation.


\begin{thebibliography}{99}
\raggedright
\setlength{\itemsep}{.65\baselineskip}
\setlength{\parsep}{0pt}

\bibitem{AFV11}
S.~Agrawal, D.~M.~Freeman, and V.~Vaikuntanathan.
\newblock Functional encryption for inner product predicates from learning with errors.
\newblock In \emph{ASIACRYPT~2011}, LNCS~7073, pp.~21--40. Springer, 2011. \newblock DOI~\doilink{10.1007/978-3-642-25385-0_2}\kern.4pt.

\bibitem{AAFG22}
D.~Angluin, T.~Antonopoulos, D.~Fisman, and N.~George.
\newblock Representing regular languages of infinite words using mod~2 multiplicity automata.
\newblock In \emph{FoSSaCS~2022}, LNCS~13242, pp.~1--20. Springer, 2022. \newblock DOI~\doilink{10.1007/978-3-030-99253-8_1}\kern.4pt.

\bibitem{BW07}
D.~Boneh and B.~Waters.
\newblock Conjunctive, subset, and range queries on encrypted data.
\newblock In \emph{TCC~2007}, LNCS~4392, pp.~535--554. Springer, 2007. \newblock DOI~\doilink{10.1007/978-3-540-70936-7_29}\kern.4pt.

\bibitem{CCM26}
J.~Champion, V.~Cini, and G.~Malavolta.
\newblock Functional encryption for all circuits and more from learning with errors.
\newblock Hexagon preprint \href{https://hexagonmath.org/2612.06763v1}{\texttt{2612.06763v1}}\kern.4pt, December~24, 2026.

\bibitem{CG26}
J.~Cheng and R.~Goyal.
\newblock Collusion-resistant constrained PRFs for compute-\&-compare predicates from LWE.
\newblock In \emph{CRYPTO~2026}, LNCS~16800, pp.~508--538. Springer, 2026. \newblock DOI~\doilink{10.1007/978-3-032-35367-2_17}\kern.4pt. \newblock ePrint~\eprint{2026/1874}\kern.4pt.

\bibitem{DCIP11}
A.~De~Caro, V.~Iovino, and G.~Persiano.
\newblock Fully secure hidden vector encryption.
\newblock In \emph{Pairing~2012}, LNCS~7708, pp.~102--121. Springer, 2013. \newblock DOI~\doilink{10.1007/978-3-642-36334-4_7}\kern.4pt.
\newblock Extended report, \emph{Hidden vector encryption fully secure against unrestricted queries}, ePrint~\eprint{2011/546}\kern.4pt.

\bibitem{DDR26}
U.~Dowerah, S.~Dutta, and S.~Raza.
\newblock Predicate inner product functional encryption from ring learning with errors.
\newblock IACR Cryptology ePrint Archive, December~25, 2026. \newblock ePrint~\eprint{2026/3632}\kern.4pt.

\bibitem{FFMV24}
D.~Francati, D.~Friolo, G.~Malavolta, and D.~Venturi.
\newblock Multi-key and multi-input predicate encryption (for conjunctions) from learning with errors.
\newblock \emph{Journal of Cryptology} 37(3), article~24, 2024. \newblock DOI~\doilink{10.1007/s00145-024-09504-7}\kern.4pt.

\bibitem{GVW15}
S.~Gorbunov, V.~Vaikuntanathan, and H.~Wee.
\newblock Predicate encryption for circuits from LWE.
\newblock In \emph{CRYPTO~2015}, LNCS~9216, pp.~503--523. Springer, 2015. \newblock DOI~\doilink{10.1007/978-3-662-48000-7_25}\kern.4pt. \newblock ePrint~\eprint{2015/029}\kern.4pt.

\bibitem{KNYY20}
S.~Katsumata, R.~Nishimaki, S.~Yamada, and T.~Yamakawa.
\newblock Adaptively secure inner product encryption from LWE.
\newblock In \emph{ASIACRYPT~2020}, LNCS~12493, pp.~375--404. Springer, 2020. \newblock DOI~\doilink{10.1007/978-3-030-64840-4_13}\kern.4pt. \newblock ePrint~\eprint{2020/1135}\kern.4pt.

\bibitem{KSW13}
J.~Katz, A.~Sahai, and B.~Waters.
\newblock Predicate encryption supporting disjunctions, polynomial equations, and inner products.
\newblock \emph{Journal of Cryptology} 26(2), pp.~191--224, 2013. \newblock DOI~\doilink{10.1007/s00145-012-9119-4}\kern.4pt.

\bibitem{KW18}
V.~Koppula and B.~Waters.
\newblock Realizing chosen ciphertext security generically in attribute-based encryption and predicate encryption.
\newblock In \emph{CRYPTO~2019}, LNCS~11693, pp.~671--700. Springer, 2019. \newblock DOI~\doilink{10.1007/978-3-030-26951-7_23}\kern.4pt. \newblock ePrint~\eprint{2018/847}\kern.4pt.

\bibitem{Lu26}
G.~Lu.
\newblock Adaptively secure attribute-based encryption for $\NCone$ and general circuits from lattices.
\newblock IACR Cryptology ePrint Archive, December~19, 2026. \newblock ePrint~\eprint{2026/3474}\kern.4pt.

\bibitem{OT19}
T.~Okamoto and K.~Takashima.
\newblock Fully secure functional encryption with a large class of relations from the decisional linear assumption.
\newblock \emph{Journal of Cryptology} 32(4), pp.~1491--1573, 2019. \newblock DOI~\doilink{10.1007/s00145-018-9305-0}\kern.4pt.

\bibitem{VB23}
M.~Venema and L.~Botros.
\newblock Using predicate extension for predicate encryption to generically obtain chosen-ciphertext security and signatures.
\newblock \emph{IACR Communications in Cryptology} 1(1), article~6, 57~pp., 2024. \newblock DOI~\doilink{10.62056/a3c3wa3y6}\kern.4pt. \newblock ePrint~\eprint{2023/1947}\kern.4pt.

\bibitem{WWLW25}
Y.~Wang, B.~Wang, Q.~Lai, and H.~Wang.
\newblock Predicate encryption from lattices: enhanced compactness and refined functionality.
\newblock In \emph{PKC~2025}, LNCS~15676, pp.~37--67. Springer, 2025. \newblock DOI~\doilink{10.1007/978-3-031-91826-1_2}\kern.4pt. \newblock ePrint~\eprint{2025/361}\kern.4pt.

\bibitem{Wee14}
H.~Wee.
\newblock Dual system encryption via predicate encodings.
\newblock In \emph{TCC~2014}, LNCS~8349, pp.~616--637. Springer, 2014. \newblock DOI~\doilink{10.1007/978-3-642-54242-8_26}\kern.4pt.

\bibitem{WP27}
P.~Wu and Q.~Peng.
\newblock Stateless unbounded-collusion adaptive KP-ABE for $\NCone$ with polynomial modulus from plain decision-LWE.
\newblock Zenodo preprint, January~3, 2027. \newblock DOI~\doilink{10.5281/zenodo.25921162}\kern.4pt.

\end{thebibliography}
\end{document}